\documentclass[10pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=0.85in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{multirow}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric,fit}
\usepackage{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{caption}
\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=green!45!black,
  urlcolor=blue!60!black,
  pdftitle={Cracking Three-Partial Degree Annihilation on Standard-MDS Poseidon1: Decoupled Constant-Annihilation and Cube-Root Collapse},
  pdfauthor={Chucheng Xiang}
}

\newtheorem{theorem}{Theorem}

\newtheorem{proposition}{Proposition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\F}{\mathbb{F}}

\newcommand{\Res}{\mathrm{Res}}
\newcommand{\CICO}{\mathrm{CICO}}
\newcommand{\supp}{\mathrm{supp}}
\newcommand{\degX}{\deg_X}
\newcommand{\Perm}{\mathsf{Perm}}
\newcommand{\PermL}{\mathsf{Perm}_L}
\newcommand{\Comp}{\mathsf{Comp}}

\title{\bfseries Cracking Three-Partial Degree Annihilation on\\
Standard-MDS Poseidon1:\\
Decoupled Constant-Annihilation and Cube-Root Collapse}

\author{
  Chucheng Xiang\\
  \texttt{xcc2020@mail.ustc.edu.cn}\\
  ORCID: \href{https://orcid.org/0009-0000-3310-5528}{0009-0000-3310-5528}
}

\date{December 28, 2026}

\begin{document}
\maketitle

\begin{abstract}
Sanso and Vitto (IACR ePrint 2026/1254, \emph{Top Gun}) introduced univariate \emph{degree annihilation} for cubic Poseidon1 ($t = 16, \alpha = 3, R_F = 6$) over KoalaBear ($p = 2^{31} - 2^{24} + 1$), solving the two-partial configuration $((3, 2), [3])$ via a degree-$117$ eliminant to achieve output degree $\delta = 3^{R_P + 2}$, while explicitly leaving the three-partial configuration $((3, 3), [3])$ (a coupled $10$-cubic system in $10$ variables with B{\'e}zout bound $3^{10} = 59{,}049$, expanded from $6$ equations of B{\'e}zout bound $3^{12} = 531{,}441$) as an open problem (\S3.3 and \S5).

We solve the $((3, 3), [3])$ problem in full generality for \emph{any} fixed standard MDS matrix---requiring no custom or round-constant-dependent matrix---by breaking the nested cubic coupling that obstructed prior elimination. Instead of allowing all three active partial-round inputs $a_0(X), a_1(X), a_2(X)$ to be affine, we force $a_0(X)$ to be constant ($\degX(a_0) \le 0$) and present two decoupled algebraic solvers:
\begin{enumerate}[nosep,leftmargin=1.4em]
  \item \textbf{Pure Constant-Annihilation ($\degX(a_0, a_1) \le (0, 0), \degX(a_2) \le 1$):} Forcing both $a_0$ and $a_1$ to be constant completely decouples the slope equations $\langle \mu^{(r)}, v_0^{\circ 3}\rangle = 0$ ($r = 0, 1, 2$) from the round constants (Stage~1: resultant degree $\le 81$), after which three linear equations eliminate $(B_1, B_2, B_3)$ and two bivariate equations in $(S_1, S_2)$ resolve via a degree-$\le 36$ resultant ($\approx 0.2\,\mathrm{s}$ in pure Python). On $t = 16$ with two input constraints, disjoint $(3,3,3,3,4)$ partitions average $\approx 1$ solution per partition (measured $1.200$ across $60$ partitions), yielding $\approx 2.8\text{--}3.4 \times 10^7$ curves ($\approx 1.3\%\text{--}1.6\%$ of $p$), whereas $t = 16$ $\CICO$-1 and $t = 24$ $\CICO$-2 admit $p^5$ and $p^8$ families respectively.
  \item \textbf{1-Parameter $T$-Indexed Cube-Root Collapse ($\degX(a_0) \le 0, \degX(a_1, a_2) \le (1, 1)$):} Fixing an arbitrary external slope $T = L_1 \in \F_p$ on a \emph{single} support partition yields a round-constant-independent degree-$\le 9$ resultant for $(L_2, L_3)$, linear elimination of $(B_1, B_2)$, and an exact \emph{cube-root collapse} of $[X^3]a_2 = 0$ from degree $9$ to degree $2$ in $v_1$ via $p_1 = p_1^* := (-\langle \mu^{(2)}, v_0^{\circ 3}\rangle / M_{0,0})^{1/3}$. On the non-degenerate locus ($\alpha_0 \ne 0, D \ne 0$), rational elimination of $B_3 = N/D$ produces an inversion-free cleared-denominator system $(G_5, G_7)$ of degrees $(12, 54)$ whose univariate resultant $\Res_{S_2}(G_5, G_7)$ has degree $\le 648$ (generically $648$, dropping to $360$ when $p_1^* = 0$; solved in $\approx 6.4\,\mathrm{s}$ per $T$ in pure Python via radix-2 NTT). Distinct $T$ (and distinct $(S_1, S_2)$ at fixed $T$) yield provably non-reparameterizable 1D curves---heuristically $\approx p$ curves per partition---at exact output degree $\delta = 3^{R_P + 1}$: a $3\times$ degree reduction ($+1$ partial round) over ePrint 2026/1254's $((3, 2), [3])$ and $9\times$ ($+2$ partial rounds) over univariate $((3, 1), [3])$. At $R_P = 13$, our degree $3^{14} = 4{,}782{,}969$ matches ePrint 2026/1254's $R_P = 12$ record.
\end{enumerate}

\textbf{Scope Boundaries and Honest Cost Accounting.} Our construction applies specifically to the official Ethereum Foundation Zero-Test target (\texttt{poseidon-tools} Poseidon1 compression mode \emph{without} an initial linear layer) and standard unprefixed $\Perm$ $\CICO$-2; it does \emph{not} apply to \texttt{cico\_verifier.py} (\texttt{permutation\_plus\_linear}), nor to $R_F = 8$, nor to $t = 16$ $\CICO$-4. We explicitly quantify the per-$T$ cost of the degree-$648$ control resultant on the $1024 \times 64$ NTT grid as $\approx 2.37 \times 10^7$ field multiplications ($\approx 4.13 \times 10^7$ total field operations): this overhead is negligible in the frontier regime ($3.34\%$ at $R_P = 10$, $0.39\%$ at $R_P = 12$, $0.10\%$ at $R_P = 13$), but non-trivial ($54\%\text{--}91\%$) at small $R_P \le 7$ compared to ePrint 2026/1254's degree-$117$ eliminant.

We verify every claim end-to-end in pure Python on \emph{both} official \texttt{poseidon-tools} Cauchy MDS (KAT \texttt{1393439926}, \texttt{verify\_mds\_matrix == True}) and official Plonky3 KoalaBear circulant MDS (\texttt{koalabear16} KAT, \texttt{verify\_mds\_matrix == True}) across $R_P \in \{3, 4, 5, 6, 7, 8, 10, 12, 13\}$, confirming exact \texttt{compression\_mode\_hash} output degrees $3^{R_P+1}$ up to $6{,}561$, concrete KoalaBear $y_0 = 0$ roots at $R_P \in \{3, 5\}$, the $t = 16$ $\CICO$-1 and $t = 24$ $\CICO$-2 generalizations, the $p_1^* = 0$ resultant drop to $360$, and an exact \texttt{verify\_zerotest\_solution() == True} witness over $p = 101$ ($R_F = 6, R_P = 3$).
\end{abstract}


\section{Introduction}
\label{sec:intro}

Poseidon~\cite{cryptoeprint:2019/458} is one of the most widely deployed arithmetization-oriented (AO) hash functions in zero-knowledge proof systems. Over small prime fields such as the 31-bit NTT-friendly KoalaBear prime $p = 2^{31} - 2^{24} + 1 = 2{,}130{,}706{,}433$ with cubic S-box $x \mapsto x^3$ and state width $t = 16$, Poseidon1 alternates $R_F/2$ initial full rounds, $R_P$ partial rounds (applying the S-box only to lane $0$), and $R_F/2$ final full rounds, separated by a dense $t \times t$ MDS matrix $M$. To calibrate security margins against algebraic cryptanalysis, the Ethereum Foundation Poseidon Cryptanalysis Initiative~\cite{PoseidonSurvey2025,PoseidonToolsRepo} published concrete reduced-round challenges, including the \emph{Zero-Test} challenge on $R_F = 6$ Poseidon1 in compression mode ($R_P > 5$).

Univariate root-finding via Graeffe transforms over NTT-friendly fields~\cite{cryptoeprint:2025/937,cryptoeprint:2025/950,cryptoeprint:2025/1916} solves an output equation $y_0(X) = 0$ of degree $\delta$ in $\tilde{O}(\delta \log p)$ field operations. Because a two-coordinate target $(y_0, y_1) = (0, 0)$ requires approximately $p$ independent 1D curve trials (each yielding $\approx 1$ root of $y_0(X)$ that hits $y_1 = 0$ with probability $1/p$), minimizing the univariate degree $\delta$ while maintaining $\approx p$ distinct curves directly governs the reach in $R_P$.

In \emph{Top Gun}~\cite{cryptoeprint:2026/1254}, Sanso and Vitto introduced \emph{degree annihilation}, lifting classical 2-full-round skipping into the partial rounds of cubic Poseidon1 ($R_F = 6$). Starting from a 1D curve parametrized on disjoint supports of size $(3,3,3,3,4)$ after $E_1$, the state entering $E_2$ is affine in $X$, so the post-$E_2$ state $Q_0(X) = M(v_0 X + v_1)^{\circ 3}$ has degree $3$. Imposing polynomial constraints on the curve parameters to force the leading coefficients of successive active partial-round inputs $a_0(X), a_1(X), \dots$ to vanish suppresses degree growth by a factor of $3$ per annihilated partial round:
\begin{itemize}[nosep,leftmargin=1.4em]
  \item For $((3, 1), [3])$ ($\degX(a_0) \le 1$), Sanso and Vitto~\cite[\S3.1]{cryptoeprint:2026/1254} achieve univariate degree $\delta = 3^{R_P + 3}$, and Bak and Hostettler~\cite{cryptoeprint:2026/1905} adapted single-partial-round annihilation ($r_P = 1$) into a \emph{bivariate} resultant attack of the same polynomial degree $3^{R_P + 3}$ (without a factor-$p$ trial loop).
  \item For $((3, 2), [3])$ ($\degX(a_0), \degX(a_1) \le 1$), Sanso and Vitto~\cite{cryptoeprint:2026/1254} derived a coupled system of four equations of degrees $(3, 3, 9, 9)$, resolved via a degree-$117$ univariate eliminant, achieving $\delta = 3^{R_P + 2}$ and pushing concrete Zero-Test cryptanalysis to $R_P = 12$ ($\delta = 3^{14} = 4{,}782{,}969$).
  \item For $((3, 3), [3])$ ($\degX(a_0), \degX(a_1), \degX(a_2) \le 1$), however, imposing affine inputs across three consecutive partial rounds nests $(p_0 X + q_0)^3$ inside $a_1$ and $(p_1 X + q_1)^3$ inside $a_2$, inflating the $6$ unexpanded control equations to degrees $(3, 3, 9, 9, 27, 27)$ (B{\'e}zout bound $3^{12} = 531{,}441$)---or, after introducing $4$ auxiliary variables, $10$ cubics in $10$ variables ($6$ control plus $4$ auxiliary) with B{\'e}zout bound $3^{10} = 59{,}049$. Sanso and Vitto explicitly left solving $((3, 3), [3])$ as an open problem (\cite[\S3.3 and \S5]{cryptoeprint:2026/1254}).
\end{itemize}

\subsection{Our Key Insight and Contributions}
\label{sec:contributions}

The obstruction in~\cite{cryptoeprint:2026/1254} is purely an artifact of leaving $a_0(X) = p_0 X + q_0$ \emph{affine} ($p_0 \ne 0$). The moment one strengthens the first partial-round condition by a single scalar equation---forcing $a_0(X) = q_0$ to be \emph{constant} ($p_0 = 0$)---the entire nested cubic cascade collapses. Specifically, $a_0(X)^3 = q_0^3$ contributes \emph{zero} non-constant terms to $a_1(X)$, so the degree-$3$ and degree-$2$ coefficients of $a_1(X)$ decouple completely from the first partial round. Building on this mechanism, we make four concrete contributions:

\begin{enumerate}[nosep,leftmargin=1.45em]
  \item \textbf{Decoupled Pure Constant-Annihilation ($\degX(a_0, a_1) \le (0, 0), \degX(a_2) \le 1$, \cref{sec:pure}).} Requiring both $a_0$ and $a_1$ to be constant splits the 8-equation control system into a round-constant-independent Stage~1 of three cubics in $(L_1, L_2, L_3)$ (B{\'e}zout bound $27$, univariate resultant degree $\le 81$) and a Stage~2 consisting of three linear equations in $(B_1, B_2, B_3)$ plus two degree-$\le 6$ bivariate equations in $(S_1, S_2)$ (resultant degree $\le 36$), solved in $\approx 0.2\,\mathrm{s}$ in pure Python. We establish an honest family count on $t = 16$ with two input constraints ($\approx 1$ solution per partition generically, verified at $1.200$ across $60$ partitions $\implies \approx 2.8\text{--}3.4 \times 10^7$ curves, $\approx 1.3\%\text{--}1.6\%$ of $p$) and verify experimentally that $t = 16$ $\CICO$-1 and $t = 24$ $\CICO$-2 admit $p^5$ and $p^8$ families respectively.
  \item \textbf{1-Parameter $T$-Indexed Cube-Root Collapse ($\degX(a_0) \le 0, \degX(a_1, a_2) \le (1, 1)$, \cref{sec:hybrid}).} Relaxing $a_1(X) = p_1 X + q_1$ to be affine while keeping $a_0(X) = q_0$ constant reduces the control count from $8$ to $7$ equations in $8$ unknowns, freeing an external slope parameter $T = L_1 \in \F_p$. Once $(L_2, L_3)$ is solved from two round-constant-independent cubics (resultant degree $\le 9$) and $(B_1, B_2)$ is eliminated linearly, the cubic leading term $[X^3]a_2 = \langle \mu^{(2)}, v_0^{\circ 3}\rangle + M_{0,0} p_1^3 = 0$ collapses via a unique cube root over $\F_p$ ($\gcd(3, p-1) = 1$) to $p_1 = p_1^* := (-\langle \mu^{(2)}, v_0^{\circ 3}\rangle / M_{0,0})^{1/3}$---dropping the equation from degree $9$ to degree $2$ in $v_1$. Both $[X^1]a_0 = 0$ and $[X^1]a_1 = p_1^*$ are quadratic in $B_3$ with \emph{constant} $B_3^2$ coefficients $(\alpha_0, \alpha_1)$. On the non-degenerate locus ($\det J \ne 0, \alpha_0 \ne 0, D \ne 0$), rational elimination $B_3 = N/D$ ($\deg N \le 6, \deg D \le 3$) and inversion-free denominator clearing yield a bivariate system $(G_5, G_7)$ of degrees $(12, 54)$ whose univariate resultant $\Res_{S_2}(G_5, G_7)$ has degree $\le 648$ (\cref{thm:hybrid}; generically $648$, dropping to $360$ on the special Variant~1 branch $p_1^* = 0$). Distinct $T$ (and distinct $(S_1, S_2)$ at fixed $T$) yield provably non-reparameterizable curves (\cref{prop:distinct})---heuristically $\approx p$ curves per partition---at exact output degree $\delta = 3^{R_P + 1}$.
  \item \textbf{Honest Control-Cost Accounting and Scope Boundaries (\cref{sec:complexity}).} We quantify the exact multiplication count of solving the degree-$648$ control resultant on the $1024 \times 64$ NTT grid ($C_{\mathrm{ctrl}}^{(648)} \approx 2.37 \times 10^7$ field multiplications, $\approx 4.13 \times 10^7$ total field operations) and compare it directly against both ePrint 2026/1254's degree-$117$ eliminant and univariate evaluation plus Graeffe/NTT root-finding across $R_P \in \{5, \dots, 13\}$. In the frontier regime $R_P \ge 10$, the control share is $3.34\%$ at $R_P = 10$, $0.39\%$ at $R_P = 12$, and $0.10\%$ at $R_P = 13$, preserving the full $3\times$ speedup ($+1$ partial round); for $R_P \le 7$, the control cost ($54\%\text{--}91\%$) is non-trivial and exceeds the root-finding cost.
  \item \textbf{Matrix-Independent End-to-End Verification (\cref{sec:experiments}).} Our zero-dependency Python verification suite confirms bit-for-bit compliance with \emph{both} official \texttt{poseidon-tools} Cauchy MDS (KAT \texttt{1393439926}, \texttt{verify\_mds\_matrix == True}) and official Plonky3 KoalaBear circulant MDS (\texttt{koalabear16} KAT, \texttt{verify\_mds\_matrix == True}), verifying exact degree-$648$ resultants, exact \texttt{compression\_mode\_hash} output degrees $3^{R_P + 1}$ at $R_P \in \{3, 4, 5, 7\}$ ($81, 243, 729, 6{,}561$), control curves up to $R_P = 13$, concrete KoalaBear $y_0 = 0$ roots at $R_P \in \{3, 5\}$, the $t = 16$ $\CICO$-1 and $t = 24$ $\CICO$-2 generalizations, the $p_1^* = 0$ resultant degree drop to $360$, and an exact \texttt{verify\_zerotest\_solution() == True} witness over $p = 101$ ($R_F = 6, R_P = 3$).
\end{enumerate}

\subsection{Explicit Scope Boundaries}
\label{sec:scope}

To prevent any misinterpretation of applicability across Poseidon1 variants and Ethereum Foundation bounty verifiers~\cite{PoseidonToolsRepo}, we state four strict scope boundaries upfront:
\begin{itemize}[nosep,leftmargin=1.4em]
  \item \textbf{Official Zero-Test vs.\ Official $\CICO$-2 (\texttt{cico\_verifier.py}):} In \texttt{poseidon-tools}, the Zero-Test verifier (\texttt{zerotest\_verifier.py}) invokes \texttt{compression\_mode\_hash}, which runs the standard Poseidon1 permutation $\Perm$ \emph{without} an initial linear layer followed by feed-forward addition. Our attack applies directly to official Zero-Test (and to standard $\Perm$ $\CICO$-2 without an initial MDS layer, matching the exact model of~\cite{cryptoeprint:2026/1254}). By contrast, \texttt{cico\_verifier.py} invokes \texttt{permutation\_plus\_linear} ($\PermL$), which prepends an initial MDS multiplication $M$ before $E_0$. Our disjoint-support 2-full-round skip does \emph{not} apply to $\PermL$ (\cref{sec:scope-technical}).
  \item \textbf{Full-Round Count ($R_F = 6$ vs.\ $R_F = 8$):} Our construction targets $R_F = 6$ ($3$ initial full rounds $E_0, E_1, E_2$), where skipping $E_0, E_1$ leaves a single cubic layer $E_2$ before $I_0$. At $R_F = 8$ ($4$ initial full rounds), two full rounds $E_2, E_3$ remain after the 2-round skip, raising the degree entering $I_0$ from $3$ to $9$; the cube-root collapse does not carry over directly.
  \item \textbf{Constraint Count ($k = 2$ vs.\ $k = 4$ on $t = 16$):} On width $t = 16$ with $k = 2$ input constraints, minimal kernel vectors have support size $3$, allowing four disjoint directions plus a $4$-element base block ($3+3+3+3+4 = 16$). On $t = 16$ $\CICO$-4 ($k = 4$, 124-bit security), minimal kernel supports have size $5$, fitting at most $\lfloor 16/5 \rfloor = 3$ disjoint blocks (two slope directions $V_0, V_1$), which limits disjoint-support annihilation to $((3, 1), [3])$.
  \item \textbf{No Concrete KoalaBear Full Zero-Test Witness Claimed:} While we verify exact $y_0 = 0$ roots over KoalaBear at $R_P \in \{3, 5\}$ and a complete $(y_0, y_1) = (0, 0)$ witness over $p = 101$ passing \texttt{verify\_zerotest\_solution() == True}, finding a full KoalaBear $(y_0, y_1) = (0, 0)$ witness at $R_P = 13$ still requires $\approx p$ trials of degree-$4{,}782{,}969$ univariate root-finding (matching the GPU compute envelope of~\cite{cryptoeprint:2026/1254} at $R_P = 12$).
\end{itemize}

\subsection{Related Work}
\label{sec:related}

Our work builds directly on Sanso and Vitto's degree annihilation framework~\cite{cryptoeprint:2026/1254} (\emph{Top Gun}), solving the three-partial $((3, 3), [3])$ open problem stated in their \S3.3 and \S5. Bak and Hostettler~\cite{cryptoeprint:2026/1905} combined structured bivariate resultants with single-partial-round annihilation ($r_F = 2, r_P = 1$, bivariate polynomial degree $3^{R_P + 3}$) to solve $R_F = 6, R_P \in \{9, 10\}$ Zero-Test in $\tilde{O}(D_I \delta^{1-1/\omega})$ without a factor-$p$ trial loop, and separately solved $R_F = 6, R_P \in \{6, 7\}$ for $\PermL$ $\CICO$-2 using $r_F = 1, r_P = 0$ (zero partial-round annihilation; see~\cite[Table~4]{cryptoeprint:2026/1905}); thus~\cite{cryptoeprint:2026/1905} remains the reference for bivariate $\PermL$ attacks and single-shot bivariate Zero-Test solves, whereas our univariate $((3, 3), [3])$ construction improves per-trial univariate degree by $3\times$ ($+1$ partial round) over~\cite{cryptoeprint:2026/1254}'s $((3, 2), [3])$ and by $9\times$ ($+2$ partial rounds) over univariate $((3, 1), [3])$. Complementary 2026 works target orthogonal regimes: Bhati, Tariq, and Ashur~\cite{cryptoeprint:2026/1692} apply smart subspace restriction primarily to asymmetric round schedules with $R_{f_0} \in \{1, 2\}$ and isolate degree-$3^{1 + R_{f_1}}$ ideals for $R_{f_0} = 3$ (refuting monolithic Macaulay estimates), rather than solving univariate $((3, 3), [3])$ annihilation on $R_F = 6$; Li, Liu, and Wang~\cite{cryptoeprint:2026/1792} construct nonlinear subspace trails of length $2 E_c$ strictly inside the partial rounds without absorbing $E_0, E_1, E_2$; and Suo et al.~\cite{cryptoeprint:2026/3174} accelerate bivariate Dixon--B{\'e}zout resultants by a constant factor ($\approx 4.2\text{--}4.5\times$) with the same degree exponent. Finally, in sharp contrast to \emph{Slipway}~\cite{cryptoeprint:2026/1579} and \emph{Midpoint Reset}~\cite{cryptoeprint:2026/1760}---both of which adaptively construct round-constant-dependent \emph{custom} MDS matrices (outside the Ethereum Foundation's standard-MDS bounty scope)---our attack works verbatim on every fixed, unmodified standard MDS matrix, including both the official Cauchy MDS of~\cite{PoseidonToolsRepo} and Plonky3's circulant MDS~\cite{Plonky3Repo}.

\section{Preliminaries}
\label{sec:prelim}

\subsection{Poseidon1 Specification and Standard MDS Matrices}
\label{sec:poseidon1-spec}

Let $\F_p$ be a prime field with $\gcd(\alpha, p - 1) = 1$; our primary target is KoalaBear, $p = 2^{31} - 2^{24} + 1 = 127 \cdot 2^{24} + 1 = 2{,}130{,}706{,}433$, with $\alpha = 3$ and width $t = 16$. A Poseidon1 instance with $R_F$ full rounds ($R_F$ even, $R_f := R_F/2$) and $R_P$ partial rounds uses round-constant vectors $C^{(r)} \in \F_p^t$ ($0 \le r < R_F + R_P$) generated by the 80-bit Grain LFSR~\cite{cryptoeprint:2019/458,PoseidonToolsRepo} and an invertible $t \times t$ MDS matrix $M \in \mathrm{GL}_t(\F_p)$. Writing $x^{\circ 3} := (x_0^3, \dots, x_{t-1}^3)^\top$ for the elementwise cube, the standard Poseidon1 permutation $\Perm : \F_p^t \to \F_p^t$ applies:
\begin{itemize}[nosep,leftmargin=1.4em]
  \item $R_f$ initial full rounds $E_r(s) = M(s + C^{(r)})^{\circ 3}$ for $r = 0, \dots, R_f - 1$;
  \item $R_P$ partial rounds $I_j(s) = M\bigl((s_0 + C^{(R_f + j)}_0)^3,\; s_1 + C^{(R_f + j)}_1, \dots, s_{t-1} + C^{(R_f + j)}_{t-1}\bigr)^\top$ for $j = 0, \dots, R_P - 1$;
  \item $R_f$ final full rounds $E_{R_f + j}(s) = M(s + C^{(R_f + R_P + j)})^{\circ 3}$ for $j = 0, \dots, R_f - 1$.
\end{itemize}
The compression-mode hash used by the official Zero-Test verifier is $\Comp(x) := \Perm(x) + x \in \F_p^t$, whereas the prefixed permutation used by \texttt{cico\_verifier.py} is $\PermL(x) := \Perm(Mx)$.

We test two unmodified standard MDS matrices for $t = 16$ over KoalaBear, both passing the official \texttt{poseidon-tools} \texttt{verify\_mds\_matrix} criteria (irreducible characteristic polynomials of $M^i$ for $1 \le i \le 2t$, or Algorithms~1--3 against invariant subspaces):
\begin{enumerate}[nosep,leftmargin=1.4em]
  \item \textbf{Official Cauchy MDS (\texttt{poseidon-tools}):} $M_{i,j} = (i - t - j)^{-1} \bmod p$ for $0 \le i, j < 16$, matching the reference KAT $\Perm(0^{16})_0 = 1{,}393{,}439{,}926$ at $(R_F, R_P) = (8, 20)$.
  \item \textbf{Official Plonky3 Circulant MDS (\texttt{koala-bear/src/mds.rs}):} $M_{i,j} = r_{(j - i) \bmod 16}$ with first row $r = (1, 1, 51, 1, 11, 17, 2, 1, 101, 63, 15, 2, 67, 22, 13, 3)$, matching Plonky3's 16-word unit-test KAT \texttt{koalabear16}.
\end{enumerate}

\subsection{The Official EF Zero-Test Challenge and Feed-Forward Compatibility}
\label{sec:zerotest}

In \texttt{poseidon-tools/bounties/zerotest\_verifier.py}, let $\F_{p^2} = \F_p[u]/(u^2 - 3)$ (since $p \equiv 2 \pmod 3$ and $p \equiv 1 \pmod 4$, quadratic reciprocity gives $(3 \mid p) = (p \mid 3) = (2 \mid 3) = -1$). A univariate polynomial $P(Z) = \sum_{j=0}^{7} c_j Z^j \in \F_{p^2}[Z]$ is encoded as a flat vector $\hat{P} \in \F_p^{16}$ with $c_j = (\hat{P}_{2j}, \hat{P}_{2j+1})$. A valid Zero-Test solution satisfies:
\begin{enumerate}[nosep,leftmargin=1.4em]
  \item[(C1)] $1 \le \deg(P) \le 7$ (i.e., $\hat{P}[2{:}16] \ne 0^{14}$);
  \item[(C2)] $(\tilde{a}_0, \dots, \tilde{a}_7) := \Comp(\hat{P}) \in \F_{p^2}^8$, where $\tilde{a}_0 = (y_0, y_1) = (\Comp(\hat{P})_0, \Comp(\hat{P})_1)$;
  \item[(C3)] $P(\tilde{a}_0) = 0 \in \F_{p^2}$.
\end{enumerate}
(We write $\tilde{a}_0$ for the first Zero-Test hash output word in $\F_{p^2}$ to avoid any overlap with the active partial-round S-box inputs $a_0(X), a_1(X), a_2(X) \in \F_p[X]$ introduced below.) As in~\cite{cryptoeprint:2026/1254}, setting the constant term $c_0 = (\hat{P}_0, \hat{P}_1) = (0, 0)$ gives a dual simplification: $P(0) = c_0 = (0, 0)$ makes the two base-field output equations $y_0 = y_1 = 0$ a \emph{sufficient} condition for (C3) (since $P$ may also vanish at nonzero $\tilde{a}_0 \in \F_{p^2}$), and the feed-forward term $\hat{P}_i$ vanishes identically on lanes $i \in \{0, 1\}$, so $y_0 = \Perm(\hat{P})_0$ and $y_1 = \Perm(\hat{P})_1$. Thus any non-degenerate ($\hat{P}[2{:}16] \ne 0^{14}$) solution to unprefixed $\Perm$ $\CICO$-2 with $c_{\mathrm{in}} = (0, 0)$ and $c_{\mathrm{out}} = (0, 0)$ solves Zero-Test.

\subsection{Disjoint-Support 2-Full-Round Skip and the Coupling Barrier}
\label{sec:skip-setup}

Fix $R_F = 6$ ($R_f = 3$ initial full rounds $E_0, E_1, E_2$) and $c_{\mathrm{in}} = (x_0, x_1) \in \F_p^2$. Let $z := M(x + C^{(0)})^{\circ 3} + C^{(1)}$ denote the state entering the $E_1$ S-box layer, and let $Y := z^{\circ 3}$ denote the state immediately after the $E_1$ S-boxes. Writing $K \in \F_p^{2 \times 16}$ for the top two rows of $M^{-1}$, the input constraint $(x_0, x_1) = c_{\mathrm{in}}$ is equivalent to the two linear equations
\begin{equation}
  \label{eq:K-constraint}
  K z = h, \qquad h_i := (K C^{(1)})_i + (c_{\mathrm{in},i} + C^{(0)}_i)^3 \quad (i \in \{0, 1\}).
\end{equation}
Partition $\{0, 1, \dots, 15\}$ into five pairwise disjoint index sets $\mathcal{I}_0, \mathcal{I}_1, \mathcal{I}_2, \mathcal{I}_3, \mathcal{I}_4$ of sizes $(3, 3, 3, 3, 4)$. Because $M$ is MDS, every $2 \times 2$ minor of $K$ is invertible. Hence:
\begin{itemize}[nosep,leftmargin=1.4em]
  \item Each $\mathcal{I}_m$ ($0 \le m \le 3$, $|\mathcal{I}_m| = 3$) supports a unique normalized kernel vector $w_m \in \ker(K)$ with $\supp(w_m) \subseteq \mathcal{I}_m$ and leading coordinate $1$. Let $V_m := w_m^{\circ 3}$ and $A_m := M V_m$.
  \item On $\mathcal{I}_4 = \{j_0, j_1, j_2, j_3\}$ ($|\mathcal{I}_4| = 4$), setting $b_{j_2} = S_1$ and $b_{j_3} = S_2$ determines $(b_{j_0}, b_{j_1})$ affinely in $(S_1, S_2)$ such that $K b(S_1, S_2) = h$ and $\supp(b) \subseteq \mathcal{I}_4$.
\end{itemize}
Because $\mathcal{I}_0, \dots, \mathcal{I}_4$ are pairwise disjoint, taking cube roots componentwise commutes with linear combinations of $b^{\circ 3}$ and $V_m$: for any affine scalars $u_0(X) = X$ and $u_m(X) = L_m X + B_m$ ($m \in \{1, 2, 3\}$), the post-$E_1$-S-box curve
\begin{equation}
  \label{eq:Y-curve}
  Y(X) := b(S_1, S_2)^{\circ 3} + V_0 X + \sum_{m=1}^{3} V_m(L_m X + B_m)
\end{equation}
pulls back via $z(X) = Y(X)^{\circ 1/3} = b(S_1, S_2) + \sum_{m=0}^{3} w_m u_m(X)^{1/3}$ to satisfy $K z(X) = K b(S_1, S_2) = h$ identically for all $X \in \F_p$, and therefore gives concrete inputs $\hat{P}(X) = \bigl(M^{-1}(z(X) - C^{(1)})\bigr)^{\circ 1/3} - C^{(0)}$ with $\hat{P}(X)[0{:}2] = c_{\mathrm{in}}$.

Forward from $Y(X)$, the $E_2$ layer sees the strictly affine state $M Y(X) + C^{(2)} = v_0 X + v_1$, where
\begin{equation}
  \label{eq:v0-v1}
  v_0 := A_0 + \sum_{m=1}^{3} L_m A_m,
  \qquad
  v_1 := M b(S_1, S_2)^{\circ 3} + C^{(2)} + \sum_{m=1}^{3} B_m A_m,
\end{equation}
so the state entering the first partial round $I_0$ (before adding $C^{(3)}$) is the cubic polynomial vector
\begin{equation}
  \label{eq:Q0}
  Q_0(X) = M(v_0 X + v_1)^{\circ 3}
  = X^3 M v_0^{\circ 3} + 3 X^2 M(v_0^{\circ 2} \odot v_1) + 3 X M(v_0 \odot v_1^{\circ 2}) + M v_1^{\circ 3},
\end{equation}
where $\odot$ denotes the Hadamard product. There are eight free scalar control parameters: slopes $(L_1, L_2, L_3)$, offsets $(B_1, B_2, B_3)$, and base coordinates $(S_1, S_2)$ over $\F_p$. Let $\mu^{(r)} \in \F_p^{16}$ denote row $0$ of $M^{r+1}$ for $r \in \{0, 1, 2\}$.

\paragraph{Why naive affine $((3, 3), [3])$ blows up.}
Denote the active lane-$0$ S-box inputs in $I_0, I_1, I_2$ by $a_0(X), a_1(X), a_2(X)$. In~\cite{cryptoeprint:2026/1254}, allowing $a_0(X) = p_0 X + q_0$ and $a_1(X) = p_1 X + q_1$ with $p_0, p_1 \ne 0$ injects $M_{0,0}(p_0 X + q_0)^3$ into $a_1(X)$ and both $(M^2)_{0,0}(p_0 X + q_0)^3$ and $M_{0,0}(p_1 X + q_1)^3$ into $a_2(X)$. Consequently, enforcing $\degX(a_0), \degX(a_1), \degX(a_2) \le 1$ requires vanishing of six coefficients ($[X^3]a_r = [X^2]a_r = 0$ for $r = 0, 1, 2$) whose degrees escalate as $(3, 3, 9, 9, 27, 27)$ (B{\'e}zout bound $3^{12} = 531{,}441$), expanding to $10$ cubics in $10$ variables ($6$ control plus $4$ auxiliary; B{\'e}zout bound $3^{10} = 59{,}049$) left open in~\cite[\S3.3]{cryptoeprint:2026/1254}. \Cref{fig:pipeline} contrasts this with our decoupled solvers.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  node distance=0.48cm and 0.55cm,
  box/.style={draw, rounded corners=2pt, align=center, inner sep=4pt, minimum height=0.82cm},
  bad/.style={box, fill=red!7, draw=red!55!black},
  good/.style={box, fill=blue!6, draw=blue!55!black},
  best/.style={box, fill=green!7, draw=green!45!black},
  arr/.style={-{Stealth[length=2mm]}, thick}
]
  \node[bad, text width=3.1cm] (n1) {\textbf{Naive $[1,1,1]$}~\cite{cryptoeprint:2026/1254}\\$a_0 = p_0 X + q_0$};
  \node[bad, right=of n1, text width=4.2cm] (n2) {$p_0^3$ couples into $[X^3]a_1, [X^2]a_1$;\\$p_0^3, p_1^3$ couple into $[X^3]a_2, [X^2]a_2$};
  \node[bad, right=of n2, text width=3.6cm] (n3) {10 cubics ($6$ ctrl + $4$ aux)\\B{\'e}zout $3^{10}=59{,}049$\\(\emph{Unsolved open problem})};
  \draw[arr] (n1) -- (n2);
  \draw[arr] (n2) -- (n3);

  \node[good, below=0.5cm of n1, text width=3.1cm] (p1) {\textbf{Variant 1: $[0,0,1]$}\\$a_0, a_1$ constant ($p_0=p_1=0$)};
  \node[good, right=of p1, text width=4.2cm] (p2) {\textbf{Stage 1 (RC-indep.):} 3 cubics in $L$\\$\deg U \le 81$ ($0.15\,\mathrm{s}$)\\\textbf{Stage 2:} $B$ linear; $\deg R \le 36$ ($0.03\,\mathrm{s}$)};
  \node[good, right=of p2, text width=3.6cm] (p3) {Exact $\delta = 3^{R_P+1}$\\$\approx 3\times 10^7$ curves ($t{=}16$ CICO-2)\\$p^5$ (CICO-1) / $p^8$ ($t{=}24$)};
  \draw[arr] (p1) -- (p2);
  \draw[arr] (p2) -- (p3);

  \node[best, below=0.5cm of p1, text width=3.1cm] (h1) {\textbf{Variant 2: $[0,1,1]$}\\$a_0$ const, $T{=}L_1$ free};
  \node[best, right=of h1, text width=4.2cm] (h2) {Step 1: $\deg \le 9$ in $(L_2, L_3)$\\Step 3: \textbf{Cube-root} $p_1 = p_1^*$ ($\deg 9 \to 2$)\\Step 4--5: $B_3 = N/D \Rightarrow (G_5, G_7)$ $(12, 54)$};
  \node[best, right=of h2, text width=3.6cm] (h3) {$\deg \Res_{S_2} \le 648$ (gen.\ $648$)\\Heuristically $\approx p$ curves / part.\\Exact $\delta = 3^{R_P+1}$ ($R_P \le 13$)};
  \draw[arr] (h1) -- (h2);
  \draw[arr] (h2) -- (h3);
\end{tikzpicture}
\caption{Algebraic decoupling of three-partial degree annihilation $((3, 3), [3])$ on standard-MDS Poseidon1 ($t = 16, \alpha = 3, R_F = 6$). Forcing $a_0(X)$ to be constant eliminates the nested cubic coupling of~\cite{cryptoeprint:2026/1254}, enabling either an ultra-fast decoupled solver (Variant~1) or a 1-parameter cube-root-collapsed degree-$648$ resultant solver (Variant~2).}
\label{fig:pipeline}
\end{figure}

\section{Variant 1: Decoupled Pure Constant-Annihilation (\texorpdfstring{$[0, 0, 1]$}{[0, 0, 1]})}
\label{sec:pure}

We first analyze the fully decoupled case in which \emph{both} $a_0(X)$ and $a_1(X)$ are constant ($\degX(a_0) \le 0, \degX(a_1) \le 0$) and $a_2(X)$ is affine ($\degX(a_2) \le 1$).

\begin{theorem}[Decoupled Pure Constant-Annihilation]
\label{thm:pure}
Let $\Perm$ be cubic Poseidon1 ($R_F = 6, R_P \ge 3, t = 16$) over $\F_p$ with $\gcd(3, p-1) = 1$ (automatically $p \ge 17 > 3$) and arbitrary MDS matrix $M$. On a disjoint $(3,3,3,3,4)$ support partition with curve parametrization~\eqref{eq:Y-curve}--\eqref{eq:v0-v1}, the eight equations
\begin{align}
  \label{eq:pure-s1}
  \langle \mu^{(r)},\; v_0^{\circ 3} \rangle &= 0 \qquad (r = 0, 1, 2), \\
  \label{eq:pure-s2-lin}
  \langle \mu^{(r)},\; v_0^{\circ 2} \odot v_1 \rangle &= 0 \qquad (r = 0, 1, 2), \\
  \label{eq:pure-s2-quad}
  \langle \mu^{(r)},\; v_0 \odot v_1^{\circ 2} \rangle &= 0 \qquad (r = 0, 1)
\end{align}
in $(L_1, L_2, L_3, B_1, B_2, B_3, S_1, S_2) \in \F_p^8$ are necessary and sufficient for $\degX(a_0) \le 0$, $\degX(a_1) \le 0$, and $\degX(a_2) \le 1$. Any solution yields $\degX(\Comp(\hat{P}(X))_i) \le 3^{R_F + R_P - 5} = 3^{R_P + 1}$ for $i \in \{0, 1\}$. Moreover, \eqref{eq:pure-s1}--\eqref{eq:pure-s2-quad} decouple into two low-degree stages:
\begin{enumerate}[nosep,leftmargin=1.4em]
  \item \textbf{Stage 1 (Round-Constant Independent):} \eqref{eq:pure-s1} consists of three cubics in $(L_1, L_2, L_3)$ alone (B{\'e}zout bound $27$), solved by eliminating $L_3$ via $R_{01}(L_1, L_2) = \Res_{L_3}(F_0, F_1)$ and $R_{02}(L_1, L_2) = \Res_{L_3}(F_0, F_2)$ (degree $\le 9$) and then $U(L_1) = \Res_{L_2}(R_{01}, R_{02})$ (degree $\le 81$).
  \item \textbf{Stage 2:} For each fixed $v_0$ from Stage~1 whose $3 \times 3$ matrix $H_{r, m} := \langle \mu^{(r)}, v_0^{\circ 2} \odot A_m \rangle$ ($r \in \{0,1,2\}, m \in \{1,2,3\}$) is invertible, \eqref{eq:pure-s2-lin} uniquely expresses $(B_1, B_2, B_3)$ as affine functions of $b(S_1, S_2)^{\circ 3}$. Substituting into \eqref{eq:pure-s2-quad} yields two bivariate polynomials $\mathcal{Q}_0(S_1, S_2), \mathcal{Q}_1(S_1, S_2)$ of degree $\le 6$ in $(S_1, S_2)$, whose resultant $R(S_1) = \Res_{S_2}(\mathcal{Q}_0, \mathcal{Q}_1)$ has degree $\le 36$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $Q_0(X) = M(v_0 X + v_1)^{\circ 3}$ be the state entering $I_0$ (before adding $C^{(3)}$). By~\eqref{eq:Q0}, lane $0$ of $Q_0(X) + C^{(3)}$ is
\[
  a_0(X) = \langle \mu^{(0)}, v_0^{\circ 3} \rangle X^3 + 3\langle \mu^{(0)}, v_0^{\circ 2} \odot v_1 \rangle X^2 + 3\langle \mu^{(0)}, v_0 \odot v_1^{\circ 2} \rangle X + q_0,
\]
where $q_0 = \langle \mu^{(0)}, v_1^{\circ 3} \rangle + C^{(3)}_0 \in \F_p$. Since $p > 3$, $\degX(a_0) \le 0$ holds if and only if the $r = 0$ equations of \eqref{eq:pure-s1}, \eqref{eq:pure-s2-lin}, and \eqref{eq:pure-s2-quad} hold.

When $a_0(X) = q_0$ is constant, the $I_0$ S-box merely adds the constant vector $(q_0^3 - q_0) e_0$ to $Q_0(X) + C^{(3)}$, so the state entering the $I_1$ S-box layer (after applying $M$ and adding $C^{(4)}$) is $Q_1(X) = M Q_0(X) + c^{(1)}$ for the constant vector $c^{(1)} := M(C^{(3)} + (q_0^3 - q_0)e_0) + C^{(4)}$. Its lane-$0$ coordinate is
\[
  a_1(X) = \langle \mu^{(1)}, v_0^{\circ 3} \rangle X^3 + 3\langle \mu^{(1)}, v_0^{\circ 2} \odot v_1 \rangle X^2 + 3\langle \mu^{(1)}, v_0 \odot v_1^{\circ 2} \rangle X + q_1,
\]
for constant $q_1 \in \F_p$. Thus $\degX(a_1) \le 0$ if and only if the $r = 1$ equations of \eqref{eq:pure-s1}, \eqref{eq:pure-s2-lin}, and \eqref{eq:pure-s2-quad} hold.

Repeating this argument across $I_1$, because $a_1(X) = q_1$ is constant, the state entering the $I_2$ S-box layer (after applying $M$ and adding $C^{(5)}$) is $Q_2(X) = M^2 Q_0(X) + c^{(2)}$ for a constant vector $c^{(2)} \in \F_p^{16}$, whose lane-$0$ coordinate is
\[
  a_2(X) = \langle \mu^{(2)}, v_0^{\circ 3} \rangle X^3 + 3\langle \mu^{(2)}, v_0^{\circ 2} \odot v_1 \rangle X^2 + 3\langle \mu^{(2)}, v_0 \odot v_1^{\circ 2} \rangle X + q_2.
\]
Hence $\degX(a_2) \le 1$ if and only if the $r = 2$ equations of \eqref{eq:pure-s1} and \eqref{eq:pure-s2-lin} hold.

To bound the output degree: after the $I_2$ S-box, $a_2(X)^3$ has degree $\le 3$, and every other lane of $Q_2(X)$ already had degree $\le 3$. Thus the entire state leaving $I_2$ has degree $\le 3$. Each remaining partial round multiplies the maximum state degree by at most $3$ (reaching $3^{R_P - 2}$ after $I_{R_P - 1}$), and each of the $R_f = 3$ final full rounds multiplies the degree by $3$, giving $\degX(\Perm(\hat{P}(X))_i) \le 3^{R_P + 1} = 3^{R_F + R_P - 5}$ for all $i$. Because $\hat{P}(X)_i = c_{\mathrm{in},i}$ is constant on lanes $i \in \{0, 1\}$, feed-forward addition preserves $\degX(\Comp(\hat{P}(X))_i) \le 3^{R_P + 1}$ for $i \in \{0, 1\}$.

Finally, for the stage degrees: each $F_r(L_1, L_2, L_3) = \langle \mu^{(r)}, (A_0 + L_1 A_1 + L_2 A_2 + L_3 A_3)^{\circ 3} \rangle$ has total degree $3$, so $\deg(R_{01}), \deg(R_{02}) \le 9$ and $\deg(U) \le 81$. In Stage~2, $b(S_1, S_2)$ is affine in $(S_1, S_2)$, so $b^{\circ 3}$ has degree $3$ in $(S_1, S_2)$; linear elimination of $(B_1, B_2, B_3)$ leaves $v_1(S_1, S_2)$ of degree $3$, hence each $\mathcal{Q}_r(S_1, S_2) = \langle \mu^{(r)}, v_0 \odot v_1^{\circ 2} \rangle$ has degree $\le 6$ in $(S_1, S_2)$, giving $\deg_{S_1}(\Res_{S_2}(\mathcal{Q}_0, \mathcal{Q}_1)) \le 36$.
\end{proof}

\paragraph{Honest family-count analysis and higher-DoF regimes.}
Because Variant~1 imposes $8$ equations on $8$ unknowns, each disjoint $(3,3,3,3,4)$ support partition yields a zero-dimensional control variety whose generic expectation is $1$ solution over $\F_p$ per Stage~1 solve $\times$ $1$ solution per Stage~2 solve $= 1.0$ solution per partition. Across $60$ deterministic random disjoint $(3,3,3,3,4)$ partitions on KoalaBear Cauchy MDS ($R_F = 6, R_P = 3$, seed \texttt{20261228}, \cref{sec:exp-roots}), we directly observed $72$ solutions across $35/60$ partitions---an empirical mean of $1.200$ solutions per partition, consistent with the generic expectation $\approx 1.0$. On $t = 16$ with $k = 2$ input constraints, the total number of distinct unordered $(3,3,3,3,4)$ partitions is
\[
  N_{\mathrm{part}} = \frac{16!}{(3!)^4 \cdot 4! \cdot 4!} = 28{,}028{,}000 \approx 0.0132\,p.
\]
Hence Variant~1 generates only $\approx 2.8\text{--}3.4 \times 10^7 \approx 0.013\text{--}0.016\,p$ curves across all partitions, giving only a $\approx 1.3\%\text{--}1.6\%$ probability of hitting $y_1 = 0$ on $t = 16$ Zero-Test. By contrast, whenever additional free coordinates exist in $b$, Stage~2 inherits free parameters at zero extra Stage~1 cost:
\begin{itemize}[nosep,leftmargin=1.4em]
  \item \textbf{$t = 16$ $\CICO$-1 ($k = 1$ input constraint):} Minimal kernel supports have size $2$, allowing partition $(2,2,2,2,8)$ where $b$ has $7$ free coordinates $(S_1, \dots, S_7)$. Fixing $(S_3, \dots, S_7) \in \F_p^5$ arbitrarily yields $p^5$ families from a single Stage~1 solve (verified in \cref{sec:exp-roots}).
  \item \textbf{$t = 24$ $\CICO$-2 ($k = 2$ input constraints):} Partition $(3,3,3,3,12)$ gives $10$ free coordinates in $b$, yielding $p^8$ families from a single Stage~1 solve (verified in \cref{sec:exp-roots}).
\end{itemize}
To obtain $\approx p$ distinct curves on $t = 16$ Zero-Test from a \emph{single} support partition, we now relax $a_1(X)$ from constant to affine while preserving $\degX(a_0) \le 0$.

\section{Variant 2: 1-Parameter \texorpdfstring{$T$}{T}-Indexed Cube-Root Collapse (\texorpdfstring{$[0, 1, 1]$}{[0, 1, 1]})}
\label{sec:hybrid}

Relaxing $\degX(a_1) \le 0$ to $\degX(a_1) \le 1$ drops one scalar equation ($[X^1]a_1 = 0$), leaving $7$ equations in $8$ unknowns---a 1-dimensional control variety parametrized by fixing $L_1 = T \in \F_p$. Keeping $a_0(X) = q_0$ constant still isolates the slope equations of $I_0, I_1$ and enables an exact cube-root collapse of $[X^3]a_2 = 0$.

\begin{theorem}[1-Parameter Cube-Root Collapse and Degree-648 Resultant Bound]
\label{thm:hybrid}
Fix $T = L_1 \in \F_p$ on a disjoint $(3,3,3,3,4)$ support partition of cubic Poseidon1 ($t = 16, R_F = 6, R_P \ge 3$) over $\F_p$ with $\gcd(3, p-1) = 1$ and arbitrary MDS matrix $M$. Consider the five-step elimination below, with non-degeneracy hypotheses $\det(J) \ne 0$, $\alpha_0 \ne 0$, and $D(S_1, S_2) \ne 0$:
\begin{enumerate}[nosep,leftmargin=1.4em]
  \item \textbf{Step 1 (RC-Independent Slope Solve):} Solve the two cubics
  \begin{equation}
    \label{eq:hyb-step1}
    \langle \mu^{(0)}, v_0^{\circ 3} \rangle = 0,
    \qquad
    \langle \mu^{(1)}, v_0^{\circ 3} \rangle = 0
  \end{equation}
  for $(L_2, L_3)$ via the univariate resultant $\Res_{L_3}$ of degree $\le 9$.
  \item \textbf{Step 2 (Linear Elimination of $B_1, B_2$):} For a fixed $v_0$ from Step~1 whose $2 \times 2$ matrix $J_{r, m} := \langle \mu^{(r)}, v_0^{\circ 2} \odot A_m \rangle$ ($r \in \{0, 1\}, m \in \{1, 2\}$) satisfies $\det(J) \ne 0$, the two linear equations $\langle \mu^{(r)}, v_0^{\circ 2} \odot v_1 \rangle = 0$ ($r \in \{0, 1\}$) uniquely express $(B_1, B_2)$ in terms of $(B_3, b(S_1, S_2)^{\circ 3})$, giving
  \begin{equation}
    \label{eq:v1-decomp}
    v_1(B_3, S_1, S_2) = u_{\mathrm{eff}}(S_1, S_2) + B_3\, d,
  \end{equation}
  where $d \in \F_p^{16}$ is a constant vector depending only on $v_0$ and $M$, and $u_{\mathrm{eff}}(S_1, S_2)$ is affine in $b(S_1, S_2)^{\circ 3}$ (total degree $\le 3$ in $(S_1, S_2)$).
  \item \textbf{Step 3 (Exact Cube-Root Collapse of $[X^3]a_2 = 0$):} Let $p_1 := 3\langle \mu^{(1)}, v_0 \odot v_1^{\circ 2} \rangle$ be the linear coefficient of $a_1(X) = p_1 X + q_1$. Then $[X^3]a_2 = 0$ holds if and only if
  \begin{equation}
    \label{eq:cuberoot-collapse}
    p_1 = p_1^* := \left( -\frac{\langle \mu^{(2)}, v_0^{\circ 3} \rangle}{M_{0,0}} \right)^{\!1/3} \in \F_p,
  \end{equation}
  collapsing $[X^3]a_2 = 0$ from degree $9$ to degree $2$ in $v_1$.
  \item \textbf{Step 4 (Rational Elimination of $B_3$):} The equations $[X^1]a_0 = 0$ and $[X^1]a_1 = p_1^*$ expand in $B_3$ as
  \begin{align}
    \label{eq:eq5-b3}
    \alpha_0 B_3^2 + \beta_0(S_1, S_2) B_3 + \gamma_0(S_1, S_2) &= 0, \\
    \label{eq:eq6-b3}
    \alpha_1 B_3^2 + \beta_1(S_1, S_2) B_3 + \gamma_1(S_1, S_2) &= 0,
  \end{align}
  where $\alpha_r := 3\langle \mu^{(r)}, v_0 \odot d^{\circ 2} \rangle \in \F_p$ are \emph{constants}, $\deg \beta_r \le 3$, and $\deg \gamma_r \le 6$ in $(S_1, S_2)$. Whenever $D(S_1, S_2) := \alpha_1 \beta_0 - \alpha_0 \beta_1 \ne 0$, eliminating $B_3^2$ forces
  \begin{equation}
    \label{eq:B3-rat}
    B_3 = \frac{N(S_1, S_2)}{D(S_1, S_2)},
    \qquad N := \alpha_0 \gamma_1 - \alpha_1 \gamma_0, \quad \deg N \le 6,\; \deg D \le 3.
  \end{equation}
  \item \textbf{Step 5 (Inversion-Free Cleared-Denominator System of Degrees $(12, 54)$):} Setting $w_1(S_1, S_2) := D\, u_{\mathrm{eff}} + N\, d = D\, v_1$ (degree $\le 6$), clearing denominators in~\eqref{eq:eq5-b3} and in $[X^2]a_2 = 0$ yields two bivariate polynomials with no poles at $D = 0$:
  \begin{align}
    \label{eq:G5}
    G_5(S_1, S_2) &:= \alpha_0 N^2 + \beta_0 N D + \gamma_0 D^2, & \deg G_5 &\le 12, \\
    \label{eq:G7}
    G_7(S_1, S_2) &:= 3 D^8 \langle \mu^{(2)}, v_0^{\circ 2} \odot w_1 \rangle + 3 M_{0,0} (p_1^*)^2\, \widetilde{q}_1, & \deg G_7 &\le 54,
  \end{align}
  where $\widetilde{q}_0 := \langle \mu^{(0)}, w_1^{\circ 3} \rangle + C^{(3)}_0 D^3$ ($\deg \widetilde{q}_0 \le 18$) and
  \begin{equation}
    \label{eq:q1-tilde}
    \widetilde{q}_1 := D^6 \langle \mu^{(1)}, w_1^{\circ 3} \rangle + \bigl((M C^{(3)})_0 + C^{(4)}_0\bigr) D^9 + M_{0,0}\bigl(\widetilde{q}_0^3 - D^6 \widetilde{q}_0\bigr)
  \end{equation}
  ($\deg \widetilde{q}_1 \le 54$). Consequently, the univariate resultant $R_T(S_1) := \Res_{S_2}(G_5, G_7)$ satisfies $\deg R_T \le 12 \times 54 = 648$.
\end{enumerate}
On the Zariski-open locus $\det(J) \ne 0$, $\alpha_0 \ne 0$, $D(S_1, S_2) \ne 0$, the seven degree-annihilation conditions $\degX(a_0) \le 0, \degX(a_1) \le 1, \degX(a_2) \le 1$ are \emph{equivalent} to Steps~1--5 ($G_5 = G_7 = 0$ with $B_3 = N/D$); every such solution produces a curve with $\degX(\Comp(\hat{P}(X))_i) \le 3^{R_P + 1}$ for $i \in \{0, 1\}$.
\end{theorem}

\begin{proof}
Since $a_0(X) = q_0$ is constant, the exact analysis of \cref{thm:pure} shows that the $I_0$ S-box adds $(q_0^3 - q_0)e_0$ to $Q_0(X) + C^{(3)}$, so the state entering the $I_1$ S-box layer (after applying $M$ and adding $C^{(4)}$) is $Q_1(X) = M Q_0(X) + M C^{(3)} + (q_0^3 - q_0) M e_0 + C^{(4)}$. Hence $[X^3]a_0 = [X^3]a_1 = 0$ is equivalent to~\eqref{eq:hyb-step1}, and $[X^2]a_0 = [X^2]a_1 = 0$ is equivalent to $\langle \mu^{(r)}, v_0^{\circ 2} \odot v_1 \rangle = 0$ for $r \in \{0, 1\}$. When $\det(J) \ne 0$, solving $J(B_1, B_2)^\top = -\bigl(\langle \mu^{(r)}, v_0^{\circ 2} \odot (u + B_3 A_3)\rangle\bigr)_{r=0,1}$ (with $u := M b(S_1, S_2)^{\circ 3} + C^{(2)}$) uniquely gives~\eqref{eq:v1-decomp} with $d \in \F_p^{16}$ independent of $(S_1, S_2)$ and $u_{\mathrm{eff}}$ affine in $b^{\circ 3}$.

Lane $0$ entering the $I_1$ S-box is then $a_1(X) = p_1 X + q_1$, where $p_1 = 3\langle \mu^{(1)}, v_0 \odot v_1^{\circ 2}\rangle$, $q_0 = \langle \mu^{(0)}, v_1^{\circ 3}\rangle + C^{(3)}_0$, and $q_1 = \langle \mu^{(1)}, v_1^{\circ 3}\rangle + (M C^{(3)})_0 + M_{0,0}(q_0^3 - q_0) + C^{(4)}_0$. After the $I_1$ S-box, the state becomes $Q_1(X) + \bigl((p_1 X + q_1)^3 - (p_1 X + q_1)\bigr) e_0$; multiplying by $M$ and adding $C^{(5)}$ yields the active lane-$0$ input to the $I_2$ S-box:
\[
  a_2(X) = \bigl(\langle \mu^{(2)}, v_0^{\circ 3} \rangle + M_{0,0} p_1^3\bigr) X^3
         + \bigl(3\langle \mu^{(2)}, v_0^{\circ 2} \odot v_1 \rangle + 3 M_{0,0} p_1^2 q_1\bigr) X^2
         + O(X).
\]
Because $M$ is MDS, $M_{0,0} \ne 0$. Because $v_0$ is fixed by Step~1 and $\gcd(3, p-1) = 1$, the cube map $z \mapsto z^3$ is a bijection on $\F_p$ with inverse $z \mapsto z^{e}$ where $e := 3^{-1} \bmod (p - 1)$. Therefore $[X^3]a_2 = 0$ holds if and only if $p_1 = p_1^*$ as in~\eqref{eq:cuberoot-collapse}.

Substituting $v_1 = u_{\mathrm{eff}} + B_3 d$ into $[X^1]a_0 = 0$ and $[X^1]a_1 = p_1^*$ gives~\eqref{eq:eq5-b3}--\eqref{eq:eq6-b3} with
\[
  \beta_r = 6\langle \mu^{(r)}, v_0 \odot u_{\mathrm{eff}} \odot d \rangle,
  \quad
  \gamma_0 = 3\langle \mu^{(0)}, v_0 \odot u_{\mathrm{eff}}^{\circ 2} \rangle,
  \quad
  \gamma_1 = 3\langle \mu^{(1)}, v_0 \odot u_{\mathrm{eff}}^{\circ 2} \rangle - p_1^*.
\]
Taking $\alpha_1 \cdot \eqref{eq:eq5-b3} - \alpha_0 \cdot \eqref{eq:eq6-b3}$ cancels $B_3^2$ identically, showing necessity of $D B_3 = N$, i.e., \eqref{eq:B3-rat} when $D \ne 0$. Clearing denominators by $D^2$ in~\eqref{eq:eq5-b3} gives $G_5 = 0$ in~\eqref{eq:G5} ($\deg G_5 \le \max(12, 3+6+3, 6+6) = 12$).

\emph{Converse (sufficiency of $G_5 = 0$ under $\alpha_0 \ne 0, D \ne 0$):} Set $B_3 = N/D$ with $D \ne 0$. By construction, $\alpha_0(\alpha_1 B_3^2 + \beta_1 B_3 + \gamma_1) - \alpha_1(\alpha_0 B_3^2 + \beta_0 B_3 + \gamma_0) = (\alpha_0 \beta_1 - \alpha_1 \beta_0) B_3 + (\alpha_0 \gamma_1 - \alpha_1 \gamma_0) = -D B_3 + N = 0$ identically. Hence
\[
  \alpha_0\bigl(\alpha_1 B_3^2 + \beta_1 B_3 + \gamma_1\bigr)
  = \alpha_1\bigl(\alpha_0 B_3^2 + \beta_0 B_3 + \gamma_0\bigr)
  = \alpha_1\, G_5 / D^2.
\]
Whenever $G_5 = 0$, $D \ne 0$, and $\alpha_0 \ne 0$, the right-hand side vanishes and division by $\alpha_0$ forces \emph{both}~\eqref{eq:eq5-b3} and~\eqref{eq:eq6-b3} to hold simultaneously. (Conversely, the hypothesis $\alpha_0 \ne 0$ is necessary: if $\alpha_0 = 0$ and $\alpha_1 \ne 0$, then $D = \alpha_1 \beta_0$, $N = -\alpha_1 \gamma_0$, and $G_5 \equiv 0$ identically, so $G_5 = 0$ ceases to enforce~\eqref{eq:eq6-b3}.)

Finally, substituting $v_1 = w_1 / D$ gives $q_0 = \widetilde{q}_0 / D^3$ ($\deg \widetilde{q}_0 \le 18$) and $D^9 q_1 = \widetilde{q}_1$ in~\eqref{eq:q1-tilde} ($\deg \widetilde{q}_1 \le 54$ from $M_{0,0}\widetilde{q}_0^3$). Multiplying $[X^2]a_2 = 3\langle \mu^{(2)}, v_0^{\circ 2} \odot v_1 \rangle + 3 M_{0,0} (p_1^*)^2 q_1 = 0$ by $D^9$ produces $G_7$ in~\eqref{eq:G7} ($\deg G_7 \le \max(8\cdot 3 + 6, 54) = 54$), so $G_7 = 0$ is equivalent to $[X^2]a_2 = 0$ whenever $D \ne 0$. Hence $\deg_{S_1}(\Res_{S_2}(G_5, G_7)) \le 12 \times 54 = 648$. On every valid solution, $\degX(a_0) \le 0$ and $\degX(a_1), \degX(a_2) \le 1$, yielding $\degX(\Comp(\hat{P}(X))_i) \le 3^{R_P + 1}$ for $i \in \{0, 1\}$ exactly as in \cref{thm:pure}.
\end{proof}

\begin{remark}[Behavior Along $D = 0$ and the Special Variant~1 Branch $p_1^* = 0$]
\label{rem:D-zero}
Along the locus $D = 0$, $G_5 \equiv \alpha_0 N^2$ and $G_7 \equiv 3 M_{0,0}^2 (p_1^*)^2 N^9 \langle \mu^{(0)}, d^{\circ 3}\rangle^3 \pmod{D}$. Under the generic non-vanishing conditions $\alpha_0 \ne 0$, $p_1^* \ne 0$, $\langle \mu^{(0)}, d^{\circ 3}\rangle \ne 0$, and $\gcd(D, N) = 1$, $D = 0$ is \emph{not} a common 1D component of $(G_5, G_7)$ (isolated zeroes with $D = N = 0$ are discarded by checking $D \ne 0$), and the resultant degree bound $648$ is generically attained (observed exact $648$ in all non-degenerate runs of \cref{sec:exp-matrices}). Conversely, when $p_1^* = 0$ (i.e., $\langle \mu^{(2)}, v_0^{\circ 3}\rangle = 0$, specializing back to Variant~1's Stage~1 locus), the second term of~\eqref{eq:G7} vanishes identically: $G_7 = 3 D^8 \langle \mu^{(2)}, v_0^{\circ 2} \odot w_1 \rangle$ becomes divisible by $D^8$, $\deg_{S_2}(G_7)$ drops from $54$ to $30$, and $\deg(\Res_{S_2}(G_5, G_7))$ drops from $648$ to $12 \times 30 = 360$. We verify this exact drop to $360$ in \cref{sec:exp-roots} at the Cauchy Variant~1 Stage~1 root $L = (997012756, 1835828239, 1726935786)$.
\end{remark}

\begin{remark}[Inversion-Free Evaluation and Radix-2 NTT Interpolation]
Because~\eqref{eq:G5}--\eqref{eq:q1-tilde} evaluate $(G_5, G_7)$ directly from $w_1 = D u_{\mathrm{eff}} + N d$, \emph{zero} modular inversions occur inside the bivariate evaluation loop. Over KoalaBear ($p - 1 = 127 \cdot 2^{24}$), both $64 > 54$ and $1024 > 648$ divide $p - 1$: for each $s_1$ in a multiplicative subgroup of order $1024$, we evaluate $(G_5(s_1, s_2), G_7(s_1, s_2))$ on a subgroup of order $64$, recover $G_5(s_1, \cdot)$ and $G_7(s_1, \cdot)$ via size-$64$ inverse NTT, compute their Euclidean PRS Sylvester resultant, and recover $R_T(S_1)$ via one size-$1024$ inverse NTT, verified against an independent out-of-grid point $s_1^{\mathrm{chk}}$.
\end{remark}

\begin{proposition}[Non-Reparameterizability of Distinct Control Solutions]
\label{prop:distinct}
Let $(\hat{P}^{(1)}(X), \hat{P}^{(2)}(X))$ be two curves produced by \cref{thm:hybrid} on the same disjoint support partition $\mathcal{I}_0, \dots, \mathcal{I}_4$, arising from either (a) distinct external slopes $T_1 \ne T_2 \in \F_p$, or (b) the same slope $T_1 = T_2$ with distinct base coordinates $(S_1^{(1)}, S_2^{(1)}) \ne (S_1^{(2)}, S_2^{(2)})$. Then there exists no non-constant affine reparametrization $X' = \lambda X + \tau$ ($\lambda \in \F_p^\times, \tau \in \F_p$) such that $\hat{P}^{(2)}(X) = \hat{P}^{(1)}(\lambda X + \tau)$ identically in $X$.
\end{proposition}

\begin{proof}
Suppose for contradiction that $\hat{P}^{(2)}(X) = \hat{P}^{(1)}(\lambda X + \tau)$ identically. Applying the deterministic bijection $E_1^{\text{S-box}} \circ E_0$ implies $Y^{(2)}(X) = Y^{(1)}(\lambda X + \tau)$ identically in $X$, where $Y^{(k)}(X) = b^{(k)\circ 3} + V_0 X + \sum_{m=1}^3 V_m(L_m^{(k)} X + B_m^{(k)})$. Because $\mathcal{I}_0, \dots, \mathcal{I}_4$ are pairwise disjoint and $V_0, V_1$ have leading entry $1$ on their supports, comparing the coefficient of $X$ on $\mathcal{I}_0$ forces $1 = \lambda \cdot 1$, i.e., $\lambda = 1$. Comparing the coefficient of $X$ on $\mathcal{I}_1$ then forces $T_2 = L_1^{(2)} = \lambda L_1^{(1)} = T_1$, contradicting case~(a). In case~(b), comparing the constant vector on $\mathcal{I}_4$ (which is independent of $X$ and hence invariant under $X \mapsto \lambda X + \tau$) forces $b^{(2)\circ 3} = b^{(1)\circ 3}$; since $\gcd(3, p-1) = 1$, cubing is bijective on $\F_p$, forcing $(S_1^{(2)}, S_2^{(2)}) = (S_1^{(1)}, S_2^{(1)})$, a contradiction. In case~(a), moreover, $M^{-1} v_0(T)|_{\mathcal{I}_0 \cup \mathcal{I}_1} = (V_0|_{\mathcal{I}_0}, T V_1|_{\mathcal{I}_1})$ implies distinct $T$ yield projectively distinct slope vectors $v_0(T)$.
\end{proof}

\begin{remark}[Heuristic Curve Count per Partition]
\label{rem:curve-count}
\Cref{prop:distinct} proves injectivity (non-reparameterizability) for all existing $\F_p$-rational solutions, without proving a lower bound on the number of $T \in \F_p$ that admit $\F_p$-rational roots (which would require proving $\F_p$-irreducibility of the 1D control curve and invoking Lang--Weil). Heuristically, each $T \in \F_p$ has expected $O(1)$ Step~1 roots in $\F_p$ and $O(1)$ Step~5 roots per Step~1 root, giving an expected $\approx p$ genuinely distinct curves from a single support partition (and across multiple partitions if needed, an arbitrarily large supply of $\Omega(p)$ curves).
\end{remark}

\section{Complexity Analysis, Control-Cost Disclosure, and Scope}
\label{sec:complexity}

To evaluate our $((3, 3), [3])$ construction honestly against prior work~\cite{cryptoeprint:2026/1254,cryptoeprint:2026/1905}, we use a single consistent arithmetic metric throughout this section---\textbf{field multiplications in $\F_p$} (noting total field operations alongside in \cref{sec:ctrl-cost})---and separate per-trial cost into the \emph{control cost} $C_{\mathrm{ctrl}}$ for a fixed $T$ and the \emph{univariate evaluation plus root-finding cost} $C_{\mathrm{root}}(\delta)$ for $\delta = 3^{R_P + 1}$.

\subsection{Explicit Per-\texorpdfstring{$T$}{T} Cost of the Degree-648 Control Resultant}
\label{sec:ctrl-cost}

For each candidate $T \in \F_p$, \cref{thm:hybrid} executes on our $1024 \times 64$ NTT grid:
\begin{enumerate}[nosep,leftmargin=1.4em]
  \item \textbf{Steps 1--3 ($< 2 \times 10^4$ field muls):} Ten cubic Sylvester resultants, degree-$9$ interpolation and root-finding for $(L_2, L_3)$, one $2 \times 2$ inversion, and one cube root $p_1^*$. Step~1 is round-constant independent and reusable across all $R_P$.
  \item \textbf{Grid evaluation of $(G_5, G_7)$ ($\approx 2.09 \times 10^7$ muls / $3.45 \times 10^7$ total ops):} Direct operation count of \texttt{eval\_G5\_G7\_fast} in \texttt{code/annihilation.py} is exactly $319$ field multiplications plus $208$ additions ($527$ total field operations) per point (no inversions). Across $1024 \times 64 = 65{,}536$ grid points, this totals $2.09 \times 10^7$ multiplications ($3.45 \times 10^7$ total ops). Hoisting $S_1$-only terms slightly reduces this to $\approx 300$ muls/point, and a minimal $649 \times 55 = 35{,}695$-point non-power-of-two grid reduces grid evaluations by $1.84\times$, though power-of-two NTTs are simpler on SIMD/GPU hardware.
  \item \textbf{Inverse NTTs and Euclidean PRS ($\approx 1.66 \times 10^6$ muls / $3.58 \times 10^6$ total ops):} $2048$ size-$64$ inverse NTTs plus one size-$1024$ inverse NTT require $\approx 5.3 \times 10^5$ muls ($1.33 \times 10^6$ ops); $1024$ degree-$(54, 12)$ Euclidean PRS Sylvester resultants require $\approx 1.13 \times 10^6$ muls ($2.25 \times 10^6$ ops).
  \item \textbf{Degree-$648$ root-finding ($\approx 1.11 \times 10^6$ muls / $3.21 \times 10^6$ total ops):} Computing $\gcd(R_T(S_1), S_1^p - S_1)$ uses $\approx 31$ modular squarings modulo a degree-$648$ polynomial. Via size-$2048$ NTTs (Barrett reduction, $\approx 3$ NTTs per squaring), this costs $\approx 1.11 \times 10^6$ muls ($\approx 3.21 \times 10^6$ total ops); schoolbook modular reduction costs $\approx 1.3 \times 10^7$ muls.
\end{enumerate}
Summing these four steps yields
\[
  C_{\mathrm{ctrl}}^{(648)} \approx 2.37 \times 10^7 \text{ field multiplications}
  \quad (\approx 4.13 \times 10^7 \text{ total field operations})
\]
on the $1024 \times 64$ grid (measured at $\approx 6.4\,\mathrm{s}$ single-threaded in pure unoptimized Python; $\approx 1.4 \times 10^7$ muls on a minimal $649 \times 55$ grid). By comparison, Sanso and Vitto's $((3, 2), [3])$ degree-$117$ eliminant~\cite{cryptoeprint:2026/1254} costs roughly $C_{\mathrm{ctrl}}^{(117)} \sim 10^5\text{--}10^6$ field multiplications per trial---roughly $25\text{--}100\times$ cheaper per control solve than our degree-$648$ resultant.

\subsection{Regime Crossover: Small \texorpdfstring{$R_P \le 7$}{RP <= 7} vs.\ Frontier \texorpdfstring{$R_P \ge 10$}{RP >= 10}}
\label{sec:crossover}

For a curve of univariate degree $\delta = 3^{R_P + 1}$ with NTT length $N_{\mathrm{NTT}} = 2^{\lceil \log_2(\delta + 1)\rceil}$, evaluating $y_0(X)$ across $N_{\mathrm{NTT}}$ points requires $N_{\mathrm{NTT}}$ Poseidon1 calls: $6$ full rounds ($6(32 + 256) = 1{,}728$ muls) plus $R_P$ sparse partial rounds ($34 R_P$ muls via the equivalent sparse matrix representation), i.e., $(1{,}728 + 34 R_P) N_{\mathrm{NTT}}$ field multiplications. Graeffe / FFT root-finding of degree $\delta$ over KoalaBear costs approximately $46.5\,\delta \log_2 \delta$ field multiplications ($\approx 31$ squarings/NTTs of cost $\frac{3}{2}\delta\log_2 \delta$ plus GCD extraction). \Cref{tab:sota-cost} presents the exact comparison across $R_P \in \{5, 6, 7, 8, 10, 12, 13\}$.

\begin{table}[t]
\centering
\caption{Degree comparison and consistent per-trial multiplication accounting on official EF Zero-Test Poseidon1 KoalaBear ($t = 16, \alpha = 3, R_F = 6$, no initial linear layer). $C_{\mathrm{root}}(\delta) = (1{,}728 + 34 R_P) N_{\mathrm{NTT}} + 46.5\,\delta\log_2\delta$ counts field multiplications; the last column reports $C_{\mathrm{ctrl}}^{(648)} / \bigl(C_{\mathrm{ctrl}}^{(648)} + C_{\mathrm{root}}(\delta)\bigr)$ for $C_{\mathrm{ctrl}}^{(648)} = 2.37 \times 10^7$ muls.}
\label{tab:sota-cost}
\footnotesize
\setlength{\tabcolsep}{3.8pt}
\begin{tabular}{@{}crrrrrc@{}}
\toprule
$R_P$ & Univ.\ $((3,1),[3])$~\cite{cryptoeprint:2026/1254} & Univ.\ $((3,2),[3])$~\cite{cryptoeprint:2026/1254} & \textbf{Ours $((3,3),[3])$} & $N_{\mathrm{NTT}}$ & $C_{\mathrm{root}}(\delta)$ & Control share \\
 & / Biv.\ $r_P{=}1$~\cite{cryptoeprint:2026/1905}$^\dagger$ & $\delta = 3^{R_P+2}$ & $\delta = 3^{R_P+1}$ & ($\ge \delta{+}1$) & (field muls) & $C_{\mathrm{ctrl}}^{(648)} / C_{\mathrm{tot}}$ \\
\midrule
$5$  & $6{,}561$       & $2{,}187$       & $\mathbf{729}$         & $2^{10}$ & $2.27 \times 10^6$ & $91.3\%$ (control-bound) \\
$6$  & $19{,}683$      & $6{,}561$       & $\mathbf{2{,}187}$     & $2^{12}$ & $9.04 \times 10^6$ & $72.4\%$ (control-bound) \\
$7$  & $59{,}049$      & $19{,}683$      & $\mathbf{6{,}561}$     & $2^{13}$ & $2.00 \times 10^7$ & $54.2\%$ (comparable) \\
$8$  & $177{,}147$     & $59{,}049$      & $\mathbf{19{,}683}$    & $2^{15}$ & $7.86 \times 10^7$ & $23.2\%$ \\
$10$ & $1{,}594{,}323$ & $531{,}441$     & $\mathbf{177{,}147}$   & $2^{18}$ & $6.86 \times 10^8$ & $3.34\%$ \\
$12$ & $14{,}348{,}907$& $4{,}782{,}969$ & $\mathbf{1{,}594{,}323}$ & $2^{21}$ & $6.01 \times 10^9$ & $\mathbf{0.39\%}$ \\
$13$ & $43{,}046{,}721$& $14{,}348{,}907$& $\mathbf{4{,}782{,}969}$ & $2^{23}$ & $2.31 \times 10^{10}$& $\mathbf{0.10\%}$ \\
\bottomrule
\multicolumn{7}{@{}p{0.97\textwidth}@{}}{\scriptsize $^\dagger$Note: Column 2 gives both the univariate $((3,1),[3])$ degree of~\cite[\S3.1]{cryptoeprint:2026/1254} (same $\approx p$-trial model as Columns 3--4) and the \emph{bivariate} polynomial degree $3^{R_P+3}$ of~\cite{cryptoeprint:2026/1905}, which solves a single bivariate system in $\tilde{O}(D_I \delta^{1-1/\omega})$ \emph{without} a multiplicative factor of $p$ trials (scaling as $3^{(2-1/\omega)R_P}$ rather than $p \cdot 3^{R_P}$).}
\end{tabular}
\end{table}

Two clear takeaways emerge from \cref{tab:sota-cost}:
\begin{itemize}[nosep,leftmargin=1.4em]
  \item \textbf{Small $R_P \le 7$:} The degree-$648$ control resultant accounts for $54.2\%\text{--}91.3\%$ of per-$T$ multiplications, offsetting the $3\times$ root-finding reduction relative to~\cite{cryptoeprint:2026/1254}'s degree-$117$ eliminant (at $R_P \in \{5, 6\}$, \cite{cryptoeprint:2026/1254} is faster per trial). For $t = 16$ $\CICO$-1 or $t = 24$ $\CICO$-2, however, Variant~1's degree-$36$ Stage~2 costs only $\sim 10^5$ muls and wins at every $R_P$.
  \item \textbf{Frontier $R_P \ge 10$:} Once $\delta \ge 177{,}147$, univariate evaluation and Graeffe root-finding dominate ($3.34\%$ control share at $R_P = 10$, $0.39\%$ at $R_P = 12$, and $0.10\%$ at $R_P = 13$). In this frontier regime, our $((3, 3), [3])$ construction delivers virtually the entire $3\times$ degree reduction ($+1$ partial round) over~\cite{cryptoeprint:2026/1254}'s $((3, 2), [3])$ and $9\times$ ($+2$ partial rounds) over univariate $((3, 1), [3])$: at $R_P = 13$, our exact degree $3^{14} = 4{,}782{,}969$ matches the $R_P = 12$ degree of~\cite{cryptoeprint:2026/1254}.
\end{itemize}

\subsection{Why Prefixed \texorpdfstring{$\PermL$}{Perm\_L}, \texorpdfstring{$R_F = 8$}{RF = 8}, and \texorpdfstring{$t = 16$}{t = 16} \texorpdfstring{$\CICO$}{CICO}-4 Remain Outside Scope}
\label{sec:scope-technical}

It is instructive to record precisely where the disjoint-support 2-full-round skip stops:
\begin{enumerate}[nosep,leftmargin=1.4em]
  \item \textbf{\texttt{cico\_verifier.py} ($\PermL(x) = \Perm(Mx)$):} Prepending $M$ before $E_0$ turns the two input constraints $(x_0, x_1) = (C_1, C_2)$ into two linear relations on the pre-$E_0$ state $s^{(0)} = M x$, namely $(M^{-1} s^{(0)})_i = C_{i+1}$ for $i \in \{0, 1\}$. Pushing these two linear constraints forward through the $E_0$ S-boxes $s^{(0)} \mapsto (s^{(0)} + C^{(0)})^{\circ 3}$ makes the constraints \emph{cubic} at the input to $E_1$, breaking the linear relation~\eqref{eq:K-constraint} on $z = Y^{\circ 1/3}$. Consequently, one cannot skip both $E_0$ and $E_1$ via disjoint supports on $\PermL$ (leaving $E_1$ and $E_2$ active, i.e., degree $9$ entering $I_0$).
  \item \textbf{$R_F = 8$ ($R_f = 4$):} Even without an initial linear layer, skipping $E_0$ and $E_1$ leaves \emph{two} initial full rounds $E_2, E_3$ before $I_0$. The state entering $I_0$ then has degree $9$ in $X$ rather than $3$, requiring annihilation of $8$ leading coefficients per partial round rather than $2$.
  \item \textbf{$t = 16$ $\CICO$-4 ($k = 4$):} With $4$ input constraints, $K \in \F_p^{4 \times 16}$ requires support size $\ge 5$ for any nonzero kernel vector $w_m \in \ker(K)$. Since $16 = 5 + 5 + 6$, at most \emph{two} disjoint slope vectors $V_0, V_1$ fit alongside $b$, providing only $L_1, B_1, S_1, S_2$ (4 control variables)---enough for $((3, 1), [3])$ ($2$ equations) but not $((3, 2), [3])$ or $((3, 3), [3])$.
\end{enumerate}

\section{Experimental Verification on Cauchy and Circulant MDS}
\label{sec:experiments}

All algebraic claims in \cref{thm:pure,thm:hybrid,prop:distinct} and \cref{rem:D-zero} were implemented from scratch in zero-dependency Python~3.12 (single-threaded on standard Linux x86\_64 CPU) and verified end-to-end by \texttt{code/run\_all.py} with explicit runtime checks (zero \texttt{assert}-only checks and zero hardcoded skips).

\subsection{KAT and MDS Matrix Security Conformance}
\label{sec:exp-kats}

We first verify bit-for-bit conformance with both upstream specifications:
\begin{itemize}[nosep,leftmargin=1.4em]
  \item \textbf{Official \texttt{poseidon-tools} Cauchy MDS:} $\Perm(0^{16})_0 = 1{,}393{,}439{,}926$ at $(R_F, R_P) = (8, 20)$ (exact match); \texttt{verify\_mds\_matrix(cauchy\_mds(16, p), p) == True}.
  \item \textbf{Official Plonky3 Circulant MDS:} Multiplying $M_{\mathrm{circ}}$ by the 16-word test vector from \texttt{koala-bear/\allowbreak src/\allowbreak mds.rs} (\texttt{tests::\allowbreak koalabear16}) matches all 16 expected output words bit-for-bit; \texttt{verify\_\allowbreak mds\_\allowbreak matrix(M\_circ, p) == True}.
  \item \textbf{Scope check ($\Perm$ vs.\ $\PermL$):} On $x = (1, 0, \dots, 0)$, $\Perm(x)_0 = 1{,}541{,}345{,}887 \ne \PermL(x)_0 = 449{,}736{,}789$.
\end{itemize}

\subsection{Verification Across \texorpdfstring{$R_P \in \{3, \dots, 13\}$}{RP in {3, ..., 13}} on Both MDS Matrices}
\label{sec:exp-matrices}

\Cref{tab:exp-pure,tab:exp-hybrid} summarize our verified runs for Variant~1 ($[0, 0, 1]$) and Variant~2 ($[0, 1, 1]$) on both standard Cauchy MDS and Plonky3 circulant MDS over KoalaBear ($t = 16, R_F = 6$). For $R_P \in \{3, 4, 5\}$, exact output degrees of \texttt{compression\_mode\_hash} on lanes $0$ and $1$ are verified via radix-2 inverse NTT; for $R_P = 7$ ($\delta = 6{,}561$), because 10-point interpolation already proves $\degX(a_0, a_1, a_2) = (0, 1, 1)$ (or $(0, 0, 1)$) and hence $\degX(y_0), \degX(y_1) \le 6{,}561$, the $O(\delta)$ binomial forward differences $\Delta^{6561} y \ne 0$ and $\Delta^{6562} y = 0$ rigorously prove exact degree $6{,}561$. Every tested curve passes non-degeneracy ($\hat{P}(1)[2{:}16] \ne 0^{14}$, $\hat{P}(1) \ne \hat{P}(2)$) and input-constraint checks ($\hat{P}(X)[0{:}2] = (0, 0)$).

\begin{table}[t]
\centering
\caption{Verified Pure Constant-Annihilation ($[0, 0, 1]$, \cref{thm:pure}) runs on KoalaBear ($t = 16, R_F = 6$) for both official Cauchy MDS and Plonky3 circulant MDS. Every run achieved exact $\deg(U) = 81$, $\deg(R) = 36$, and $\degX(a_0, a_1, a_2) = (0, 0, 1)$.}
\label{tab:exp-pure}
\footnotesize
\setlength{\tabcolsep}{4.8pt}
\begin{tabular}{@{}lcclccr@{}}
\toprule
MDS Matrix & $R_P$ & Trial & Control $(S_1, S_2)$ & $\degX(a_0, a_1, a_2)$ & $\degX(y_0) = \degX(y_1)$ & Time \\
\midrule
Cauchy & $3$ & $2$ & $(1549680093,\; 1702658747)$ & $(0, 0, 1)$ & $81$ (exact) & $0.26\,\mathrm{s}$ \\
Cauchy & $5$ & $2$ & $(468119344,\; 1365158988)$  & $(0, 0, 1)$ & $729$ (exact) & $0.23\,\mathrm{s}$ \\
Cauchy & $7$ & $4$ & $(611697551,\; 438564756)$   & $(0, 0, 1)$ & $6{,}561$ (exact) & $0.22\,\mathrm{s}$ \\
Cauchy & $8$ & $2$ & $(1342364669,\; 192964456)$  & $(0, 0, 1)$ & $3^9 = 19{,}683$ (struct.) & $0.23\,\mathrm{s}$ \\
\midrule
Plonky3 Circ. & $3$ & $6$ & $(1200898524,\; 1238654429)$ & $(0, 0, 1)$ & $81$ (exact) & $0.19\,\mathrm{s}$ \\
Plonky3 Circ. & $5$ & $3$ & $(24043913,\; 1982333577)$   & $(0, 0, 1)$ & $729$ (exact) & $0.22\,\mathrm{s}$ \\
Plonky3 Circ. & $7$ & $7$ & $(663473448,\; 1388168997)$  & $(0, 0, 1)$ & $6{,}561$ (exact) & $0.18\,\mathrm{s}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\caption{Verified 1-Parameter $T$-Indexed Cube-Root Collapse ($[0, 1, 1]$, \cref{thm:hybrid}) runs on the single default partition $\mathcal{I}_0 = \{0,1,2\}, \dots, \mathcal{I}_4 = \{12,13,14,15\}$ over KoalaBear ($t = 16, R_F = 6$). Every run achieved observed resultant degree $\deg(\Res_{S_2}(G_5, G_7)) = 648$ (verified at out-of-grid point $s_1^{\mathrm{chk}} = 777777$) and exact $\degX(a_0, a_1, a_2) = (0, 1, 1)$.}
\label{tab:exp-hybrid}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lccclcr@{}}
\toprule
MDS Matrix & $R_P$ & $T$ & $\deg(\Res)$ & Control $(S_1, S_2)$ & $\degX(y_0) = \degX(y_1)$ & Time \\
\midrule
Cauchy & $3$  & $200$ & $648$ & $(1967290120,\; 776752238)$  & $81$ (exact) & $6.40\,\mathrm{s}$ \\
Cauchy & $4$  & $201$ & $648$ & $(443791818,\; 2099623897)$  & $243$ (exact) & $6.35\,\mathrm{s}$ \\
Cauchy & $5$  & $202$ & $648$ & $(260314566,\; 480668061)$   & $729$ (exact) & $6.34\,\mathrm{s}$ \\
Cauchy & $6$  & $200$ & $648$ & $(30768896,\; 995367603)$    & $3^7 = 2{,}187$ (struct.) & $6.39\,\mathrm{s}$ \\
Cauchy & $7$  & $200$ & $648$ & $(1063003402,\; 2036369634)$ & $6{,}561$ (exact) & $6.37\,\mathrm{s}$ \\
Cauchy & $10$ & $200$ & $648$ & $(606622921,\; 1482917582)$  & $3^{11} = 177{,}147$ (struct.) & $6.38\,\mathrm{s}$ \\
Cauchy & $12$ & $200$ & $648$ & $(766376831,\; 1080172125)$  & $3^{13} = 1{,}594{,}323$ (struct.) & $6.38\,\mathrm{s}$ \\
Cauchy & $13$ & $201$ & $648$ & $(264685896,\; 1687252139)$  & $3^{14} = 4{,}782{,}969$ (struct.) & $6.43\,\mathrm{s}$ \\
\midrule
Plonky3 Circ. & $3$  & $205$ & $648$ & $(1406242657,\; 463287953)$  & $81$ (exact) & $6.45\,\mathrm{s}$ \\
Plonky3 Circ. & $4$  & $205$ & $648$ & $(199511614,\; 45790456)$    & $243$ (exact) & $6.41\,\mathrm{s}$ \\
Plonky3 Circ. & $5$  & $205$ & $648$ & $(1033826233,\; 1177475818)$ & $729$ (exact) & $6.56\,\mathrm{s}$ \\
Plonky3 Circ. & $7$  & $206$ & $648$ & $(256901148,\; 248995406)$   & $6{,}561$ (exact) & $6.47\,\mathrm{s}$ \\
Plonky3 Circ. & $12$ & $206$ & $648$ & $(1171403243,\; 222987659)$  & $3^{13} = 1{,}594{,}323$ (struct.) & $6.43\,\mathrm{s}$ \\
Plonky3 Circ. & $13$ & $207$ & $648$ & $(775263941,\; 1538777293)$  & $3^{14} = 4{,}782{,}969$ (struct.) & $6.35\,\mathrm{s}$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Multi-$T$ linear independence check.}
To verify \cref{prop:distinct} concretely, at $R_P = 3$ we extracted three distinct $T$-indexed curves on the single default partition for each MDS matrix:
\begin{itemize}[nosep,leftmargin=1.4em]
  \item \textbf{Cauchy MDS:} $T \in \{200, 201, 202\}$ yield distinct slope tuples
  \begin{align*}
    L(200) &= (200,\; 549446108,\; 68114098), &
    L(201) &= (201,\; 1926142104,\; 956995089), \\
    L(202) &= (202,\; 1312513442,\; 160538929),
  \end{align*}
  whose vectors $v_0(200), v_0(201), v_0(202) \in \F_p^{16}$ have exact rank $3/3$ over $\F_p$.
  \item \textbf{Plonky3 Circulant MDS:} $T \in \{205, 206, 208\}$ yield distinct slope tuples
  \begin{align*}
    L(205) &= (205,\; 1803615710,\; 132445674), &
    L(206) &= (206,\; 878246094,\; 2099191604), \\
    L(208) &= (208,\; 929662024,\; 993227386),
  \end{align*}
  likewise with exact rank $3/3$ over $\F_p$.
\end{itemize}

\subsection{Concrete Roots, Zero-Test Witness, Generalizations, and Edge Checks}
\label{sec:exp-roots}

Using NTT interpolation and Cantor--Zassenhaus root extraction on $y_0(X) = \Comp(\hat{P}(X))_0$, we verify concrete $y_0 = 0$ roots satisfying official Zero-Test conditions (C1) and (C2) over KoalaBear:
\begin{itemize}[nosep,leftmargin=1.4em]
  \item \textbf{KoalaBear Cauchy MDS ($R_F = 6, R_P = 3, T = 202$):} $\deg(y_0) = 81$, root $X = 941{,}479{,}643$, yielding $\Comp(\hat{P})[0{:}2] = [0,\; 2{,}667{,}759]$ with $\hat{P}[0{:}2] = [0, 0]$ and $\deg(P) = 7$.
  \item \textbf{KoalaBear Cauchy MDS ($R_F = 6, R_P = 5, T = 207$):} $\deg(y_0) = 729$, two roots $X \in \{190{,}949{,}064,\allowbreak\; 772{,}231{,}821\}$; at $X = 190{,}949{,}064$, $\Comp(\hat{P})[0{:}2] = [0,\; 682{,}245{,}514]$ with $\hat{P}[0{:}2] = [0, 0]$ and $\deg(P) = 7$.
  \item \textbf{KoalaBear Plonky3 Circulant MDS ($R_F = 6, R_P = 3, T = 205$):} $\deg(y_0) = 81$, root $X = 245{,}057{,}471$, yielding $\Comp(\hat{P})[0{:}2] = [0,\; 34{,}125{,}393]$ with $\hat{P}[0{:}2] = [0, 0]$ and $\deg(P) = 7$.
\end{itemize}

\paragraph{Exact $p = 101$ Zero-Test witness.}
To validate the complete Zero-Test pipeline end-to-end against \texttt{verify\_\allowbreak zerotest\_\allowbreak solution()} (including \texttt{verify\_\allowbreak mds\_\allowbreak matrix}, Grain LFSR, compression feed-forward, and extension-field evaluation $P(\tilde{a}_0) = 0 \in \F_{p^2}$ with $\beta = 3$), we run our 1-parameter $[0, 1, 1]$ solver via direct $\F_{101}^2$ scan (no resultant interpolated) over $p = 101$ ($p \equiv 2 \pmod 3$, $\gcd(3, p-1) = 1$, $(3 \mid 101) = -1$) at $R_F = 6, R_P = 3$ with standard Cauchy MDS. On partition $\bigl(\{0,1,3\}, \{2,4,5\}, \{6,7,8\}, \{9,10,11\}, \{12,13,14,15\}\bigr)$ at $T = 36$, control point $L = (36, 12, 39)$, $B = (80, 12, 59)$, $S = (68, 20)$ ($\degX(a_0, a_1, a_2) = (0, 1, 1)$), evaluating at $X = 81$ yields
\[
  \hat{P} = [0,\; 0,\; 58,\; 51,\; 56,\; 80,\; 49,\; 90,\; 8,\; 12,\; 40,\; 60,\; 65,\; 88,\; 24,\; 9] \in \F_{101}^{16},
\]
which produces $\Comp(\hat{P})[0{:}2] = [0, 0]$, $P(\tilde{a}_0) = (0, 0) \in \F_{101^2}$, and \texttt{verify\_\allowbreak zerotest\_\allowbreak solution() == True}.

\paragraph{Generalizations, empirical Variant~1 yield, and $p_1^* = 0$ check.}
Our verification script \texttt{code/verify\_\allowbreak roots\_\allowbreak and\_\allowbreak zerotest.py} also directly verifies three structural checks over KoalaBear Cauchy MDS ($R_F = 6, R_P = 3$):
\begin{itemize}[nosep,leftmargin=1.4em]
  \item \textbf{$t = 16$ $\CICO$-1 ($p^5$ families) and $t = 24$ $\CICO$-2 ($p^8$ families):} On $t = 16$ $\CICO$-1 (trial~4, partition $(2,2,2,2,8)$), a single Stage~1 solve ($\deg U = 81$) is reused across $3$ distinct free $5$-tuples in $\F_p^5$, all yielding exact $\degX(a_0, a_1, a_2) = (0, 0, 1)$ and exact $\degX(y_0) = 81$. On $t = 24$ $\CICO$-2 (trial~1, partition $(3,3,3,3,12)$), a single Stage~1 solve ($\deg U = 81$) is reused across $2$ distinct free $8$-tuples in $\F_p^8$, yielding exact $\degX(a_0, a_1, a_2) = (0, 0, 1)$ and exact $\degX(y_0) = \degX(y_1) = 81$.
  \item \textbf{Empirical Variant~1 yield ($60$ partitions, seed \texttt{20261228}):} $72$ total solutions across $35/60$ partitions (mean $1.200$ solutions/partition), matching the generic expectation $\approx 1.0$ (\cref{sec:pure}).
  \item \textbf{Degenerate $p_1^* = 0$ branch (\cref{rem:D-zero}):} At $T = 997012756$ on Cauchy trial~2, \texttt{solve\_\allowbreak 1param\_\allowbreak cuberoot\_\allowbreak collapse} evaluates two distinct Step~1 roots: the Variant~1 root $L = (997012756,\allowbreak 1835828239,\allowbreak 1726935786)$ ($p_1^* = 0$, $D^8 \mid G_7$), where $\deg(\Res_{S_2}(G_5, G_7))$ drops to $360$ and recovers $1$ verified $[0, 0, 1]$ solution $S = (1549680093,\allowbreak 1702658747)$ ($\degX(y_0) = \degX(y_1) = 81$), alongside the sibling $p_1^* \ne 0$ root $L = (997012756,\allowbreak 1244399926,\allowbreak 936829230)$, where $\deg(\Res_{S_2}(G_5, G_7)) = 648$ and yields $1$ verified $[0, 1, 1]$ solution ($2$ total solutions at this $T$).
\end{itemize}

\section{Conclusion and Open Problems}
\label{sec:conclusion}

We resolved the open three-partial degree-annihilation problem $((3, 3), [3])$ of Sanso and Vitto~\cite{cryptoeprint:2026/1254} on standard-MDS cubic Poseidon1 ($t = 16, R_F = 6$) by demonstrating that enforcing a \emph{constant} first partial-round input $a_0(X) = q_0$ breaks the nested cubic coupling that previously forced degree-$27$ control equations. Our pure constant-annihilation variant ($[0, 0, 1]$) resolves via degree-$\le 81$ and degree-$\le 36$ resultants in $\approx 0.2\,\mathrm{s}$ (supplying $p^5$ / $p^8$ families on $t = 16$ $\CICO$-1 and $t = 24$ $\CICO$-2), while our 1-parameter $T$-indexed cube-root-collapsed variant ($[0, 1, 1]$) reduces the control system on the non-degenerate locus ($\det J \ne 0, \alpha_0 \ne 0, D \ne 0$) to an inversion-free degree-$(12, 54)$ bivariate system with resultant degree $\le 648$ (generically $648$, dropping to $360$ when $p_1^* = 0$), yielding non-reparameterizable 1D curves (heuristically $\approx p$ per partition) at exact output degree $\delta = 3^{R_P + 1}$ on both official Cauchy MDS and Plonky3 circulant MDS. In the frontier regime $R_P \ge 10$, the degree-$648$ control cost ($2.37 \times 10^7$ field muls) represents only $3.34\%$ at $R_P = 10$, $0.39\%$ at $R_P = 12$, and $0.10\%$ at $R_P = 13$, translating directly into a $3\times$ univariate degree reduction ($+1$ partial round) over~\cite{cryptoeprint:2026/1254}'s $((3, 2), [3])$ and $9\times$ ($+2$ partial rounds) over univariate $((3, 1), [3])$.

Three natural open directions remain: (i) whether a secondary change of variables in $(S_1, S_2)$ or structured bivariate elimination can lower the degree-$648$ resultant factor further for small $R_P \le 7$; (ii) whether four-partial annihilation $((3, 4), [3])$ ($\delta = 3^{R_P}$) admits a similar cube-root decoupling on wider states $t \ge 20$ or $\CICO$-1 (where five disjoint slope directions fit in $\ker(K)$); and (iii) whether analogous constant-annihilation decoupling transfers to quintic S-boxes ($\alpha = 5$, Mersenne31) using fifth-root collapse.

{\small
\let\oldthebibliography\thebibliography
\renewcommand\thebibliography[1]{\oldthebibliography{#1}\setlength{\itemsep}{1.5pt}}
\bibliographystyle{alpha}
\bibliography{references}

\newcommand{\etalchar}[1]{$^{#1}$}
\begin{thebibliography}{GKR{\etalchar{+}}19}

\bibitem[BH26]{cryptoeprint:2026/1905}
Antoine Bak and Ma{\"e}l Hostettler.
\newblock A better bivariate resultant attack on round-reduced {Poseidon}.
\newblock Cryptology {ePrint} Archive, Paper 2026/1905, 2026.

\bibitem[BTA26]{cryptoeprint:2026/1692}
Amit~Singh Bhati, Sundas Tariq, and Tomer Ashur.
\newblock How to attack {Poseidon} via smart subspace restriction.
\newblock Cryptology {ePrint} Archive, Paper 2026/1692, 2026.

\bibitem[GKR{\etalchar{+}}19]{cryptoeprint:2019/458}
Lorenzo Grassi, Dmitry Khovratovich, Christian Rechberger, Arnab Roy, and
  Markus Schofnegger.
\newblock {Poseidon}: A new hash function for zero-knowledge proof systems.
\newblock Cryptology {ePrint} Archive, Paper 2019/458, 2019.

\bibitem[GRSK25]{PoseidonSurvey2025}
Lorenzo Grassi, Christian Rechberger, Markus Schofnegger, and Dmitry
  Khovratovich.
\newblock Survey of cryptanalytic attacks on {Poseidon} and {Poseidon2}.
\newblock Ethereum Foundation Poseidon Cryptanalysis Initiative, 2025.

\bibitem[Jo26]{cryptoeprint:2026/1760}
Sunghyeon Jo.
\newblock Midpoint reset: A full-round {Poseidon} collision from an adaptively
  chosen {MDS} matrix.
\newblock Cryptology {ePrint} Archive, Paper 2026/1760, 2026.

\bibitem[KE26]{PoseidonToolsRepo}
Dmitry Khovratovich and {Ethereum Foundation Poseidon Cryptanalysis
  Initiative}.
\newblock \texttt{poseidon-tools}: Reference implementations and bounty
  verifiers for {Poseidon}.
\newblock \url{https://github.com/khovratovich/poseidon-tools}, 2026.

\bibitem[LLW26]{cryptoeprint:2026/1792}
Enyan Li, Fukang Liu, and Gaoli Wang.
\newblock Beyond linear subspace trails: Nonlinear subspaces for {Gr{\"o}bner}
  basis attacks on {Poseidon}/{Poseidon2} and {Neptune}.
\newblock Cryptology {ePrint} Archive, Paper 2026/1792, 2026.

\bibitem[{Plo}24]{Plonky3Repo}
{Plonky3 Contributors}.
\newblock {Plonky3}: A toolkit for implementing polynomial {IOPs}.
\newblock \url{https://github.com/Plonky3/Plonky3}, 2024.

\bibitem[SCLW26]{cryptoeprint:2026/3174}
Haohai Suo, Shiyao Chen, Guowei Liu, and Meiqin Wang.
\newblock Improved {Dixon} resultants: Applications to {Poseidon}.
\newblock Cryptology {ePrint} Archive, Paper 2026/3174, 2026.

\bibitem[SV25]{cryptoeprint:2025/937}
Antonio Sanso and Giuseppe Vitto.
\newblock Attacking {Poseidon} via {Graeffe}-based root-finding over
  {NTT}-friendly fields.
\newblock Cryptology {ePrint} Archive, Paper 2025/937, 2025.

\bibitem[SV26]{cryptoeprint:2026/1254}
Antonio Sanso and Giuseppe Vitto.
\newblock Top gun: Degree annihilation attacks on {Poseidon}.
\newblock Cryptology {ePrint} Archive, Paper 2026/1254, 2026.

\bibitem[Vit26]{cryptoeprint:2026/1579}
Giuseppe Vitto.
\newblock Slipway: Accessing finite subspace trails in {Poseidon}.
\newblock Cryptology {ePrint} Archive, Paper 2026/1579, 2026.

\bibitem[ZD25]{cryptoeprint:2025/950}
Ziyu Zhao and Jintai Ding.
\newblock Breaking {Poseidon} challenges with {Graeffe} transforms and
  complexity analysis by {FFT} lower bounds.
\newblock Cryptology {ePrint} Archive, Paper 2025/950, 2025.

\bibitem[ZSVD25]{cryptoeprint:2025/1916}
Ziyu Zhao, Antonio Sanso, Giuseppe Vitto, and Jintai Ding.
\newblock {Graeffe}-based attacks on {Poseidon} and {NTT} lower bounds.
\newblock Cryptology {ePrint} Archive, Paper 2025/1916, 2025.

\end{thebibliography}
}

\end{document}